\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{amsmath,amsthm,amssymb,mathtools,bm}
\usepackage{booktabs,array,longtable,tabularx,enumitem,graphicx,tikz,xcolor}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[letterpaper,textwidth=6.09in,textheight=8.86in,centering,headheight=15pt,headsep=17pt,footskip=30pt]{geometry}
\definecolor{mrink}{HTML}{173A48}
\usepackage[pdfencoding=auto,unicode=true,colorlinks=true,linkcolor=mrink,citecolor=mrink,urlcolor=mrink,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{construction}[theorem]{Construction}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\Sym}{Sym}

\newcommand{\FF}{\mathbb F}

\definecolor{teal}{HTML}{087368}
\definecolor{rust}{HTML}{96381C}

\newcommand{\arref}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}

\definecolor{accent}{HTML}{175A57}
\hypersetup{pdftitle={Symmetric squares without tensor squares and amalgamation in rank three},pdfauthor={Kevin Cui},pdfkeywords={matroid, symmetric square, tensor product, amalgamation, weak order, Fano plane, excluded minor},pdfsubject={Matroid theory},pdflang={en-US},pdfdisplaydoctitle=true}
\makeatletter
\def\ps@paper{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\vbox{\hbox to\textwidth{\color{mrink}\footnotesize\sffamily Symmetric squares and rank-three amalgamation\hfil Kevin Cui\qquad\thepage}\vskip 4pt\hrule height .35pt}}\let\@evenhead\@oddhead}
\makeatother
\title{Symmetric squares without tensor squares and amalgamation in rank three}
\author{Kevin Cui}
\date{31 December 2026}
\begin{document}
\pagestyle{paper}
\thispagestyle{plain}
\noindent{\small\sffamily\bfseries\color{accent} PREPRINT\hfill 31 December 2026}\par
\vskip 6pt\hrule height .55pt\vskip 20pt
\begin{center}
{\LARGE\bfseries\color{mrink}Symmetric squares without tensor squares\\and amalgamation in rank three\par}
\vspace{11pt}
{\large Kevin Cui\par}
\end{center}
\medskip
\begin{quote}\small
\noindent\textbf{Abstract.} We construct two thirteen-point matroids and a fourteen-point matroid that admit a symmetric square but no tensor square. This answers one direction of Anderson's question on the existence of the two powers. Each example is simple, 3-connected and of rank three. Every proper minor is representable over a field, yet none of the examples admits a symmetric cube or two successive symmetric squares. More generally, suppose that a finite simple rank-three matroid is partitioned so that each collinear triple lies in one part. Any prescribed symmetric squares of the parts admit a greatest simultaneous extension in the weak order. We prove this by constructing a rank-six matroid on the mixed pairs and establishing a rank formula for amalgamation. The proof includes finite certificates. In ranks at most two every prescribed symmetric square has a greatest ordered lift.

\end{quote}

\newcommand{\EF}{F_7}
\newcommand{\EN}{F_7^{-}}
\newcommand{\EX}{M_{\ast}}
\newcommand{\EG}{\mathcal G}
\newcommand{\EC}{\mathcal C}

\section{Introduction}
\label{E:intro}

A representation of a matroid $M$ over a field gives two ways to
multiply its columns. One may keep the order of the two factors and
use $v_a\otimes v_b$, or use the unordered product of the corresponding
linear forms $\ell_a\ell_b$. In rank three the first construction
has rank nine and the second has rank six. Both retain a copy of
$M$ when one factor is fixed at a nonloop. The difference of three
ranks is enough for the unordered construction to work even when
the ordered construction is impossible.

Anderson \cite[Question~2.27]{Anderson} asked whether a matroid
can admit a symmetric power of a given degree without a tensor
power of that degree, or conversely. The converse direction was
established in \emph{Tensor products, symmetric squares, and matroid
representability} \cite[Theorem~C]{Sprev}. The non-Pappus matroid
admits tensor powers of every degree but has no symmetric square.
We establish the other direction in degree two. All powers in this
paper have the full prescribed rank.

\subsection{The examples}

Write $\EF$ for the Fano plane and $\EN$ for the non-Fano plane,
obtained by declaring one of the seven three-point lines of $\EF$
to be independent. Take disjoint copies of these two planes and
truncate their direct sum to rank three. Denote the result by $\EX$.
Its dependent triples are precisely those already present on the
individual sides.

\begin{theorem}\label{E:sep}
The matroid $\EX$ is simple and $3$-connected. It has an ordinary
symmetric square. It has no ordered tensor power of any degree
$d\ge2$ and no ordinary symmetric power of any degree $d\ge3$.
\end{theorem}

The obstruction to an ordered square is known. The Fano and non-Fano
planes cannot be the factors of a full tensor product
\cite[Theorem~7.5(a), Remark~7.8]{BGL}. Both planes remain spanning
restrictions of $\EX$. Their mixed rectangle in a tensor square would
have to carry just such a product. In an ordinary symmetric square of
$\EX$ the mixed rectangle still spans, but it need only have rank six.
The problem is to realise that rank while keeping all the prescribed
fibres, including the incidences across the two planes in each fibre.

We give two proofs of the existence of a square. One specifies a
rank-six matroid directly on the $105$ unordered pairs with repetition
and has a certificate with $104$ orbit representatives. The second
follows from the general amalgamation theorem below. Identifying a
single point across the planes gives two further examples, each on
thirteen points. For all three examples, every proper minor is
representable over some field. Moreover, no choice of a symmetric
square admits a further symmetric square
(Theorem~\ref{E:three}). The arguments for the cube and for two
successive squares use different sets of labels.

\subsection{A structural explanation}

Let $\mathcal S(M)$ be the poset of ordinary symmetric squares on
the given labels. The weak order is inclusion of families of
independent sets. For a finite simple rank-three matroid, join
points into one part whenever a chain of intersecting collinear
triples links them. Isolated points give singleton parts. A square
on the full matroid restricts to a square on each part. We show
that one can prescribe all these restrictions independently.

More precisely, for any partition $A_1,\ldots,A_s$ in which no
collinear triple crosses parts, let $\pi$ restrict a square to
the pure pairs of the individual parts. Theorem~\ref{E:components}
constructs an order-preserving map
\[
 G:\prod_{i=1}^s\mathcal S(M|A_i)\longrightarrow\mathcal S(M)
 \quad\text{with}\quad
 \pi G=\mathrm{id},\qquad
 W\le G(\mathbf Q)\ \Longleftrightarrow\ \pi(W)\le\mathbf Q .
\]
In particular, among all squares extending prescribed data there
is a greatest one. This statement concerns a fixed tuple of
restrictions. It does not imply existence of a greatest element
for every plane. Its maximal elements and its connected components in
the weak order can both be read off from the parts.

The rank threshold for the existence of an ordered lift is also
sharp. For any matroid of rank at most two we can lift
\emph{each specified square} to an ordered square so that
forgetting the order induces a quotient. There is a greatest such
lift (Theorem~\ref{E:ranktwo}). This supplies a partial answer to
the structural question in \cite[Question~2.26]{Anderson}.
Theorem~\ref{E:sep} shows why the conclusion cannot hold generally
in rank three.

\subsection{Proofs and finite verification}

Section~\ref{E:main} treats the two degree-two assertions for
$\EX$. Section~\ref{E:diagonal} extracts a Fano restriction on
the diagonal of every symmetric square containing the corresponding
degree-one configuration, and completes the proof of
Theorem~\ref{E:sep}. Sections~\ref{E:glue} and~\ref{E:universal}
construct an amalgamation in two stages. The first gives a
minimum formula for its rank. The second constructs a matroid on
the mixed rectangle to which the formula applies twice.
Section~\ref{E:order} proves the greatest-extension property.
Section~\ref{E:minor} treats minimal obstructions.
Section~\ref{E:lift} proves the lifting results and gives an
exact degree bound for distinguishing ordered slots by assigning
them different multiplicities.

The finite checks occur in Propositions~\ref{E:rank6}
and~\ref{E:thirteen} and Lemma~\ref{E:uniform}. The first two
test explicit certificates. The lemma reduces a statement for
arbitrary finite planes to $40\,924$ pairs of local incidence
patterns. We give the algorithms, intermediate counts and input
data or generation rules, as well as verification programs in the
supplement. Run \texttt{python3 anc/run.py} from the extracted
source directory, with assertions enabled. The files specific to
this paper are in \texttt{anc/E/}. Certificate files there have
tab-separated entries, with no header. The first two entries give
the capacity and orbit size. The remaining data specify the pairs
in the representative. The programs use exact operations on finite
sets and integers. The two proofs for the fourteen-point example use
different positive certificates and share a sufficient condition
for the augmentation axiom.

\subsection{Conventions on powers}

All matroids here are finite. A plane means a simple rank-three
matroid, and a line is a flat of rank two. A line may have only
two points. A row and a column will always refer to labelled
copies in the indicated product. If $U,V\subseteq E$ then
$UV=\{uv:u\in U,\ v\in V\}$ is a set of unordered pairs.
Write $uV$ for $\{u\}V$. In a grid of ordered pairs we instead
use $U\times V$.

For a set $E$ write $\Sym^i E$ for the multisets of size $i$ on $E$,
in monomial notation. We use the conventions of
\cite[Definition~2.12, Proposition~2.17]{Anderson}. For a loopless rank-$r$ matroid $M$ on $E$, an
ordinary symmetric power of degree $d$ has matroids $Q_1=M,\ldots,Q_d$
on $\Sym^i E$ in the respective degrees. Multiplication by each fixed
monomial of degree $d-i$ identifies $Q_i$ with the labelled restriction
to its multiples. The top rank is $\binom{r+d-1}{d}$. In degree two
this asks for rank $\binom{r+1}{2}$ and a copy of $M$ on every row
$xE$, with $x\in E$. In any degree the monomials on a basis of $M$
span by substitution in one position at a time. Their number gives
independence at the top. The corresponding statement holds below the
top by multiplying by a fixed monomial on the same basis. Products
between two lower degrees can be tested after multiplying into the
top degree. Thus the lower matroids have the required ranks and
compatibilities. If loops are present, monomials containing them are
loops and can be deleted and restored throughout. For rank zero we
use all-loop matroids.

An ordered tensor product on $E_1\times\cdots\times E_d$ is a matroid
whose rank on every box $X_1\times\cdots\times X_d$ is
$\prod_i r_i(X_i)$, where $r_i$ are the factor ranks. Taking all
factors equal defines an ordered tensor power. The box rule can be
checked by the full rank and the labelled fibres
\cite[Lemma~2.2]{Anderson}. Here each fibre with nonloop fixed
entries is a copy of its factor, and tuples containing a loop are
loops. A product of bases
spans by substitution, and its size then implies independence.
Extending bases of subsets proves the box rule. This also explains
why the rank clause in the question is essential. Over a field,
products of linear forms give the ordinary powers because
multiplication by a nonzero form is injective and products of basis
forms are a basis of the space of homogeneous forms. The ordered
tensor product of representing columns gives the box rule by the
same basis test.

\section{The fourteen-point example}\label{E:main}
\subsection{Labels and connectivity}

Number the seven nonzero binary triples by their binary values
$1,\ldots,7$. Write $\oplus_2$ for bitwise addition modulo two.
On one copy $A$ the three-point lines are precisely
$\{i,j,i\oplus_2 j\}$ for $i\ne j$. On a second copy $B$ omit
the line $\{3,5,6\}$. These are $\EF$ and $\EN$, respectively.
For example the same zero-one columns over the rationals represent
the second plane. The triple of weight-two columns has determinant
of absolute value two, and all the other binary lines express the
sum of two columns with disjoint supports. A binary independent triple
has odd integer determinant.

Put $E=A\sqcup B$. The rank function of the truncation is
\[
 r_{\ast}(X)=\min\{3,r_{\EF}(X\cap A)+r_{\EN}(X\cap B)\}.
\]
All distinct pairs are independent. A triple meeting both sides is a
basis, and the only dependent triples are the thirteen displayed by
the line rule. Every line therefore has at most three points. In any
partition with both sides of size at least two, one side spans and the
other has rank at least two. No element is a coloop. This proves the
connectivity assertion of Theorem~\ref{E:sep}.

\subsection{Eight cells that span the ordered rectangle}

The ordered obstruction is due to B\'erczi, Geh\'er, Imolay,
Lov\'asz, Padr\'o and Schwarcz \cite[Theorem~7.5(a), Remark~7.8]{BGL}.
The short proof below specialises their construction to two matroids,
so that all rank inequalities become ordinary line substitutions.

\begin{lemma}\label{E:eight}
On $A\times B$, suppose the rows are copies of $\EN$ and the columns
are copies of $\EF$ under the given labellings. The rank is at most
eight.
\end{lemma}
\begin{proof}
Write $ij$ for the ordered cell with row $i$ and column $j$. Start with
\[
 11,\quad 12,\quad 21,\quad 24,\quad 42,\quad 44,\quad 36,\quad 63 .
\]
Each successive line in the following display belongs to the closure
of the preceding cells. The first column specifies the fibres used.
\[
\begin{array}{ll}
\text{rows }1,2,4 &13,\ 25,\ 46\\
\text{columns }1,2,3,4,6 &31,\ 52,\ 73,\ 64,\ 76\\
\text{rows }3,6 &37,\ 67\\
\text{column }7 &57\\
\text{row }5 &55\\
\text{column }5 &75
\end{array}
\]
Now $73,75,76$ span row $7$, since $356$ is a basis on the second
side. Each of columns $1,2,4$ already contains a line of three
spanned points avoiding row $7$. Adding row $7$ spans all three
columns. They span every row.
\end{proof}

Consequently a tensor square of any matroid containing these two
restrictions would have a rank-nine rectangle of rank at most eight.
In a higher power fix a nonloop in every extra position. This proves
the entire ordered assertion of Theorem~\ref{E:sep}.

\subsection{A sufficient condition for a system of rank bounds}

We give a finite proof of the positive assertion with all of its input
data included below. The certificate is small because an admissible set
of six points can be tested by upper bounds on its intersections with
certain blocks. There is no need to store all the bases.

Let $P$ be finite, let $\EC$ be a collection of subsets of $P$ including
$P$, and let $c$ assign a nonnegative integer to each member. Call
$I\subseteq P$ admissible when
\begin{equation}\label{E:admissible}
                 |I\cap X|\le c(X)\qquad(X\in\EC).
\end{equation}
A cover of $S$ is a family of blocks and individual points whose union
contains $S$. Its cost is the sum of their capacities, charging one for
each individual point. In particular the cost of covering $S$ bounds
$|I\cap S|$ for every admissible $I$.

\begin{lemma}[Overlapping bounds]\label{E:cover}
Suppose that for every intersecting incomparable pair $X,Y\in\EC$
there is a block $H$ containing $X\cup Y$ and a cover of $X\cap Y$
of cost at most $c(X)+c(Y)-c(H)$. Then the admissible sets are the
independent sets of a matroid on $P$.
\end{lemma}
\begin{proof}
The empty set is admissible and the system is hereditary. For a fixed
admissible $I$ call $X$ tight if equality holds in
\eqref{E:admissible}. If $X,Y$ are intersecting incomparable tight
blocks, then
\[
 |I\cap H|\ \ge\ |I\cap(X\cup Y)|
 =c(X)+c(Y)-|I\cap X\cap Y|\ \ge\ c(H).
\]
Hence $H$ is tight. It follows that the inclusion-maximal tight blocks
are pairwise disjoint. If $J$ is admissible and no element of
$J\setminus I$ can be added to $I$, then each such element belongs to
a tight block. Inside each maximal tight block $J$ has at most as many
points as $I$, and outside their union $J$ is a subset of $I$.
Thus $|J|\le |I|$, proving augmentation.
\end{proof}

The condition is deliberately sufficient. It works with a sparse
family of bounds. In particular it requires no formula for the join
of disjoint blocks in a lattice of flats. For comparison, Bonin
and de Mier \cite[Theorem~3.2]{BdM} characterise
rank assignments on the full lattice of cyclic flats. No claim that
the supplied blocks exhaust that lattice is needed here.

\subsection{The rank-six certificate}\label{E:cert}

Take $P=\Sym^2 E$, of size $105$. Label the first plane by
$\mathtt{a},\ldots,\mathtt{g}$ and the second by
$\mathtt{h},\ldots,\mathtt{n}$ in increasing order of their local
numbers. Each word of two letters denotes one point of $P$.
Let $\EG$ consist of the permutations preserving the two planes
separately and carrying their respective lists of lines to themselves.
Each acts on words by relabelling and then sorting the two letters.
Enumeration of the $7!$ permutations on each side gives $168$ and $24$
choices, for a group of order $4032$. The orbit of a block consists of
its distinct images.

The list in Appendix~\ref{E:data}, also supplied as
\texttt{certificate.tsv}, specifies one block per line, with
its capacity in the first column and orbit size in the second.
Include every block in its orbit with that capacity. Include $P$
itself with capacity six. The following are intermediate counts for
the entire construction. The program \texttt{verify.py} checks
the orbit counts, row restrictions, rank and augmentation.
\[
\begin{array}{c|rrrrr}
 c &2&3&4&5&6\\\hline
 \text{listed representatives}&12&20&34&38&0\\
 \text{distinct blocks}&199&708&2214&7622&1
\end{array}
\]

\begin{proposition}\label{E:rank6}
The bounds specified above present a rank-six matroid in which each
row is a labelled copy of $\EX$.
\end{proposition}
\begin{proof}
Here are full instructions for the finite part of the proof.
Order the points of $P$ lexicographically and give a set $X$ the
integer code $\sum_{p_i\in X}2^i$, starting at $i=0$. Generate each
orbit by the permutation test above, discarding repeated images within
the orbit. Check the printed sizes and that no two orbits intersect.
For each orbit use its least-code member as representative. Since
the action preserves the blocks and capacities, it suffices to test
each of these $104$ representatives against every block.

For an intersecting incomparable pair $X,Y$ set $S=X\cap Y$ and
$t=c(X)+c(Y)-6$. If $|S|\le t$, use $H=P$ and individual points.
Otherwise, if either capacity is five, take $H=P$ again. For the
remaining pairs take $H$ of least capacity containing $X\cup Y$ by
scanning the blocks containing the least point of $X\cup Y$. Write
$u=c(X)+c(Y)-c(H)$. Apply the following test. The recursive procedure
only returns true when a cover of cost at most $u$ has been exhibited.
\begin{quote}\small\ttfamily
Cover(S,u)\\
\hspace*{1em}if size(S) <= u return true\\
\hspace*{1em}if u < 2 return false\\
\hspace*{1em}e = least point of S\\
\hspace*{1em}if Cover(S minus \{e\},u-1) return true\\
\hspace*{1em}for Z containing e with c(Z) <= u and size(S intersect Z) > c(Z)\\
\hspace*{2em}if Cover(S minus Z,u-c(Z)) return true\\
\hspace*{1em}return false
\end{quote}
Termination follows from removing $e$. A successful step charges either
one for $e$ or the capacity of the chosen block. Among $1\,117\,376$
ordered tests, $614\,025$ are disjoint or nested and $425\,892$
more pass the first cardinality test. For the remaining tests the
following table records successful calls by the two capacities, with
the representative indexing the row.
\[
\begin{array}{c|rrrr}
 &2&3&4&5\\\hline
 2&174&919&3672&0\\
 3&505&2911&3778&12904\\
 4&1210&2386&9230&10180\\
 5&0&3306&5699&20585
\end{array}
\]
The entries sum to $77\,459$, accounting for all pairs. This proves
augmentation by Lemma~\ref{E:cover}.

Finally every row is a block of capacity three. Every two points are
admissible. For each $x\in E$ and each triple of distinct letters
$i,j,k$, check that $\{xi,xj,xk\}$ is contained in a block of capacity
two exactly when $\{i,j,k\}$ is a line of the input. This is a test
of $14\binom{14}{3}=5096$ triples against the list of $199$
three-element blocks. It gives precisely $14\cdot13=182$ dependent
triples in rows. The set
\[
 \{\mathtt{aa},\mathtt{ab},\mathtt{ad},\mathtt{bb},
             \mathtt{bd},\mathtt{dd}\}
\]
satisfies all bounds, by taking the intersection size with each
block. Since $P$ has capacity six, this proves the rank and finishes
the finite verification.
\end{proof}

The certificate proves the existence claim without a representation
of the square. In fact a representation over a field would restrict
to a representation of every row, which is impossible already by
Lemma~\ref{E:eight} and the ordinary vector tensor product.

\section[The Fano diagonal]{The Fano diagonal and the failure in degree three}
\label{E:diagonal}
\subsection{The quadrangle and the diagonal}

The characteristic-two identity $(u+v)^2=u^2+v^2$ suggests a
question in an arbitrary matroid. Can incidences alone force the
squares of three collinear points to be collinear? A triangle by
itself cannot do so. On the three forms $u,v,u+v$ over the rationals
the squares are independent. In a Fano plane the extra points
supply exactly the missing incidences.

\begin{lemma}[Opposite products]\label{E:opp}
Let $x,y,z$ be independent points and take $X,Y,Z$ on the lines
$yz,xz,xy$, respectively, with all six points distinct in a simple
matroid. Suppose that $X,Y,Z$ are collinear. In any ordinary
symmetric square, the three labels $xX,yY,zZ$ form a circuit.
\end{lemma}
\begin{proof}
We recall the quadrangle argument in the proof for the
non-Desargues matroid \cite[Section~5.4]{Sprev}. The three labels belong to the closure of
$xy,xz,yz$. They also belong to the closure of $xY,xZ,YZ$.
Indeed $xY,xZ$ span $xX$, and $xY,YZ$ span $yY$ because $y$
is on the line $xZ$. The third inclusion is obtained with $Y,Z$
interchanged. The union of the two generating triples has rank at
least four, since $xY,xz$ span $xx$. Submodularity gives rank at
most two for the opposite products. Any two are independent. For
example $xX$ and $yY$ lie on the lines through $xy,xz$ and $xy,yz$
respectively. Those lines meet only in the parallel class of $xy$
since $xy,xz,yz$ are independent. Neither product is in that class.
\end{proof}

\begin{theorem}[Fano diagonal]\label{E:fano}
If $M$ has a restriction $F$ isomorphic to $\EF$, then in every
ordinary symmetric square of $M$ the seven labels $x^2$ for $x\in F$
form the same labelled Fano matroid.
\end{theorem}
\begin{proof}
It suffices to work inside $\Sym^2 F$, which has rank six by the
monomial basis property. Fix a line $a,b,c$ and choose $d$ outside
it. In a binary labelling of the plane put
\[
 c=a+b,\qquad e=a+d,\qquad f=b+d,\qquad g=c+d.
\]
These sums record incidences of $F$, with no linear assumption on
the square. The points $e,f,g$ are independent and the points
opposite them are $a,b,c$, respectively. By Lemma~\ref{E:opp}
the labels $ae,bf,cg$ form a circuit.

The four labels $aa,ad,bb,bd$ span $cd$ in the $d$-row and
$ae,bf$ in the $a$- and $b$-rows. They therefore span $cg$ and
then $cc$. Their union with $aa,ab,bb$ is independent of size
five after repetitions are removed, by the basis $a,b,d$.
Since $aa,ab,bb$ also span $cc$, submodularity gives
\[
             r(\{aa,bb,cc\})\le 4+3-5=2.
\]
Any two different squares are independent by a monomial basis.
Three squares of a basis of $F$ are independent for the same reason,
and they span all seven squares by the line relations. This proves
the assertion.
\end{proof}

\begin{theorem}[Extracting a tensor from a cube]\label{E:cube}
If a matroid $M$ with a Fano restriction $F$ has an ordinary symmetric
cube, the labels $x^2y$ for $x\in F$ and $y\in E(M)$ carry a tensor
product of $F$ with $M$.
\end{theorem}
\begin{proof}
After deletion of loops, each fixed $y$ gives the preceding diagonal
by multiplication from degree two. Each fixed $x$ gives a full
copy of $M$. Extend a basis $D$ of $F$ to a basis $B$ of $M$.
The $3r(M)$ words $x^2y$ with $x\in D$ and $y\in B$ are distinct
basis monomials. They span by substitution using the two families
of fibres. This gives the full rank and hence the box rule. Loops
may be restored in the second factor.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{E:sep}]
Proposition~\ref{E:rank6} supplies the square. By
Theorem~\ref{E:cube} a cube would give a tensor product of
$\EF$ with $\EX$, and restricting the second coordinate to $B$
would contradict Lemma~\ref{E:eight}. Every higher ordinary power
contains a cube on fixing a multiplier. The ordered and connectivity
assertions were proved in Section~\ref{E:main}.
\end{proof}
\section[Amalgamation in rank six]{Amalgamating prescribed squares of planes}
\label{E:glue}
\subsection{The closure theorem}

The disjoint-plane example suggests a closure property in which the
two input squares can be chosen independently. Here a plane means a
finite simple matroid of rank three, as in Section~\ref{E:intro}.

\begin{theorem}[Truncated sums of planes]\label{E:planes}
Let $M_1,\ldots,M_s$ be planes on pairwise disjoint sets, $s\ge 1$.
Their rank-three truncated direct sum admits an ordinary symmetric
square if and only if every $M_i$ does. Moreover, one may prescribe
the entire labelled square on each summand in advance.
\end{theorem}

The rank-three truncation in this statement is important. For example,
the untruncated direct sum of the Fano and non-Fano planes has no
square, as its mixed block would have to be a tensor product.
Indeed the union of the two bases is then a basis, so all nine mixed
products of their elements would be independent, contradicting
Lemma~\ref{E:eight}. Both
individual planes have squares from their indicated fields, so
Theorem~\ref{E:planes} gives a second proof of the positive assertion
of Theorem~\ref{E:sep}. The proof of the closure theorem separates
the finite combinatorics of a mixed grid from the rank argument
that attaches arbitrary prescribed squares.

\subsection{A rank formula over indexed flats}

Fix a plane $M$ on $A$. On its lattice of flats put
\[
 h(\varnothing)=0,\quad h(\{a\})=3,\quad h(L)=5,\quad h(A)=6,
\]
where $L$ ranges over the lines. For two flats $I,J$ let
\[
 d_h(I,J)=h(I)+h(J)-h(I\cap J)-h(I\vee J).
\]
Here and below $\vee$ denotes closure of the union in the relevant
matroid. For a matroid $P$ and flats $X,Y$ write
$d_P(X,Y)$ for the same expression using its rank.

Suppose a rank-six matroid $P$ has distinguished rank-three flats
$V_a$ for $a\in A$. Put $V_I=\cl_P(\bigcup_{a\in I}V_a)$ for flats
$I$ of $M$. We require that $V_I$ have rank $h(I)$ and that
$V_I\vee V_J=V_{I\vee J}$. In particular $V_A$ is the whole ground
set. The support $\sigma(X)=\{a:V_a\subseteq X\}$ of a flat $X$ is
a flat of $M$, since the join condition gives closure under spanning
sets.
In the applications there are no loops.
We shall use the inequality
\begin{equation}\label{E:defect}
             d_P(X,Y)\ \ge\ d_h(\sigma(X),\sigma(Y))
                  \qquad\text{for flats }X,Y\text{ of }P .
\end{equation}
It is imposed on only one of the two matroids in the following lemma.

\begin{lemma}[Rank amalgamation]\label{E:amalgam}
Let $P,Q$ be two such matroids on disjoint sets, with distinguished
families $V_a,U_a$ respectively, indexed by the same $M$. If $P$
satisfies \eqref{E:defect}, then for $Z=Z_P\sqcup Z_Q$ the formula
\begin{equation}\label{E:min}
 r(Z)=\min_{I\text{ flat of }M}
 \big\{r_P(Z_P\cup V_I)+r_Q(Z_Q\cup U_I)-h(I)\big\}
\end{equation}
defines a rank-six matroid extending both $P$ and $Q$. On $V_a\sqcup U_a$
it induces the rank-three truncation of the direct sum of the two
distinguished restrictions.
\end{lemma}
\begin{proof}
Each term is nondecreasing and changes by at most one on insertion of
a point. The minimum is integral, is zero at the empty set and has the
same increment bounds. On the ground set of $P$ or $Q$ use
$I=\varnothing$, observing that all other terms are at least as large.
The choice $I=A$ bounds total rank by six. On $V_a\sqcup U_a$ the
empty and singleton choices give the minimum of the rank sum and
three, since every nonempty choice costs at least three.

For an arbitrary input $Z$, choose an inclusion-maximal minimiser $I$
and form
\[
 X_P=\cl_P(Z_P\cup V_I),\qquad X_Q=\cl_Q(Z_Q\cup U_I).
\]
Their supports are both exactly $I$. For if $V_a$ lies in $X_P$
with $a\notin I$, enlarge $I$ to $I'=I\vee\{a\}$. The first rank is
unchanged and the second increases by at most $h(I')-h(I)$ by
submodularity over $U_I$. This contradicts maximality. The argument
with the two sides interchanged is identical. Also the set
$X_P\sqcup X_Q$ has the same rank as $Z$, using the same minimiser.

Apply this construction to $Z$ and $W$, obtaining $X_P,X_Q,I$ and
$Y_P,Y_Q,J$. For the union use $I\vee J$ in \eqref{E:min}, and for the
intersection use $I\cap J$. The two ranks for the union are bounded
by the ranks of $X_P\vee Y_P$ and $X_Q\vee Y_Q$. The intersection
ranks are bounded by those of $X_P\cap Y_P$ and $X_Q\cap Y_Q$.
Consequently
\[
\begin{split}
 r(Z)+r(W)-r(Z\cup W)-r(Z\cap W)
 \ \ge\ d_P(X_P,Y_P)+d_Q(X_Q,Y_Q)-d_h(I,J)\ \ge\ 0 .
\end{split}
\]
This proves the rank axioms. The argument about maximal minimisers
also shows that when $Z$ is a flat of the resulting matroid its two
parts are precisely the closed sets $X_P,X_Q$ above.
\end{proof}

In an ordinary symmetric square $Q$ of $M$ use the rows $aA$ for
the distinguished family. Indeed $U_I=IA$ is a flat of rank $h(I)$.
For a point or a line, a basis of $I$ extends to a basis of $M$.
Those monomials in the latter basis with at least one letter from the
former span $IA$, giving the stated ranks. To see flatness directly
for a line, every label avoiding the line extends the span to the
whole square by substitution. More explicitly, if $uv$ avoids $I$,
then $uI$ and $uv$ span $uA$, and $I\cup\{u\}$ spans $M$. For a point
$a$ and a pair $uv$ avoiding it, choose a line through $a$ avoiding
both $u$ and $v$ if one exists. Otherwise the two points belong to
distinct lines through $a$, in which case $a,u,v$ are a basis and
$uv$ is outside the row span by the monomial basis. If $u,v$ lie
on the same line through $a$, a different line through $a$ always
exists. This proves flatness. The join assertion follows by
substitution.

\subsection{Requirements on the mixed grid}

Let $N$ be another plane on $B$, disjoint from $A$. Write
$V_x=\{x\}\times B$ and $W_b=A\times\{b\}$. The following conditions
on a matroid $R$ on $A\times B$ will suffice.
\begin{enumerate}[label=\textup{(G\arabic*)}]
\item Each row is a copy of $N$ and each column a copy of $M$.
\item The rank is six. Upon contracting $V_x$, the remaining cells
$(y,b)$ are represented by classes $(xy,b)$, where $xy$ in this pair
denotes the line $\cl_M\{x,y\}$. There are no loops outside $V_x$.
Two such cells are parallel precisely for identical classes.
The simplification has rank three and a triple of different classes
is dependent precisely when one of the two coordinates is constant.
\item The assertion of \textup{(G2)} holds also with rows and columns
interchanged.
\end{enumerate}
Section~\ref{E:universal} constructs such a grid for every $M,N$.
For example, in \textup{(G2)} the first coordinate ranges over
the lines of $M$ through $x$. It has at least two possible values.
Lines of size two in the simplified grid need no exceptional rule.

It follows that $V_I=I\times B$ for each flat $I$ of $M$, with rank
$h(I)$ and the required joins. In fact the row for $y\ne x$ projects
to an entire line with first coordinate $xy$, whose closure includes
exactly the rows on that line, modulo $V_x$. The analogous assertion
holds for columns. The full column $W_b$ and the full row $V_x$
together form a flat of rank five, by the other coordinate in the
same projection.

\begin{lemma}\label{E:slack}
Any grid satisfying \textup{(G1)--(G3)} satisfies \eqref{E:defect}
for either indexing family.
\end{lemma}
\begin{proof}
Use rows. Comparable supports give zero on the right. A proper flat
with support a line $L$ is exactly $V_L$, since this already has
rank five. Two different line supports therefore give equality.
A flat $X$ with singleton support $x$ has rank $3+i$ with
$0\le i\le2$. In addition to $V_x$ it contains exactly one of the
following sets, as read off in the projection at $x$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Nothing if $i=0$.
\item A section $(D\setminus\{x\})\times\{b\}$ if $i=1$, for a line
$D$ through $x$.
\item Two sections on different lines through $x$ in distinct columns,
or the remainder of an entire column, if $i=2$.
\end{enumerate}
Indeed a line of the projection with constant first coordinate would
enlarge the support. The two-section case accounts for all other
lines except the constant second coordinate. Against $V_L$ with
$x\notin L$, the intersection has rank at most $i$. Each section
meets the strip in at most one point, and a column meets it in a
line. Since the join spans, this gives the required defect two.

Consider distinct singleton supports $x,y$, with flats $X,Y$ of
ranks $3+i,3+j$. Write $L=xy$ and
$r_R(X\vee Y)=5+u$ with $u=0$ or $1$. The desired inequality is
\begin{equation}\label{E:intersection}
                  r_R(X\cap Y)\le i+j-u.
\end{equation}
A flat with support $y$ contains at most one cell of $V_x$, since
two cells there would span the first-coordinate line in the projection
at $y$. If $i=0$, this proves the bound for $j=2$. For $j=1$ a
nonempty intersection requires a section on $L$, giving $u=0$.
For $i=j=0$ the intersection is empty and $u=0$.

For $i=j=1$ consider the columns of the sections. If different, only
the two row centres can contribute, one cell each. Both contribute
only if both sections use $L$, which gives $u=0$. If the column is
the same, the intersection in it is that of two lines. They are
equal only when both are $L$, again giving $u=0$. For $i=1,j=2$
the part in $V_x$ has size at most one. The additional section,
completed by its centre in $V_x$, is a line in a column. If $Y$
contains two points of this line it contains its centre as well, so
the entire intersection has rank at most two. This proves the
bound in both orders.

Finally suppose $i=j=2$. It suffices to prove rank at most three.
If one flat is a row together with an entire column, its row contributes
at most one cell. Its column meets the other flat in rank at most two
unless the latter contains that column, in which case the row
contribution is already in the column. In the remaining case both
flats have two sections. Complete each section by its row centre.
A common completed line must be $L$ in a single column. If present,
it accounts for all intersection cells on $V_x$ and $V_y$, and the
other two completed lines meet in at most one point. Without a
common completed line, each shared section column contributes at most
one point. There are at most two shared columns. If both $V_x$ and
$V_y$ contribute, each flat has a section on $L$ and these sections
are in different columns. In either such column the intersection is
confined to the contributing centre. At most one more column can
contribute outside the centres. If at most one centre contributes,
the two shared columns give at most two further cells. This proves
\eqref{E:intersection} in the last case.
\end{proof}

\subsection{Attaching the second square}

Use Lemma~\ref{E:amalgam} on $R$ and the given square $Q$ of $M$.
Call the result $P$. Its columns $W_b$ are still the sets $A\times
\{b\}$ in the original grid. Before the second attachment we must
check that the defect estimate survives for this family.

\begin{lemma}\label{E:second}
In $P$, the columns are a distinguished family for $N$ and satisfy
\eqref{E:defect} with that indexing plane.
\end{lemma}
\begin{proof}
The ranks and the joins of column spans are preserved on the
restriction $R$. For a proper flat $J$ of $N$, the strip
$S=A\times J$ is a flat of $R$ containing no full row. It remains
a flat in $P$. For $q$ on the added square the empty choice in
\eqref{E:min} gives $r_R(S)+1$ on $S\cup\{q\}$, and any nonempty
choice costs at least $r_R(S\cup V_x)\ge r_R(S)+1$ for a row $x$
in that choice. The full strip spans by total rank.
For the estimate, take any proper flat $X$ containing
a column $W_b$. The last observation of Lemma~\ref{E:amalgam} gives
its two closed parts $X_R,X_Q$ with the same row support $I$.

When $I$ is empty, $r_P(X)=r_R(X_R)+r_Q(X_Q)$.
When $I$ is nonempty, $X_R$ contains $W_b\cup V_x$ for some $x$.
This flat has rank five, forcing equality $X_R=W_b\cup V_x$ and
$I=\{x\}$. Since $5\ge r_P(X)=5+r_Q(X_Q)-3$, we have $X_Q=U_x$. Consequently
every exceptional flat has the form
\[
                  (W_b\cup V_x)\sqcup U_x
\]
and has rank five. Its only complete column is $W_b$.

Only incomparable nonempty column supports require checking.
For two ordinary flats the intersection and join ranks are at most
the sums of the corresponding ranks in $R$ and $Q$, using the empty
index in \eqref{E:min}. Thus the defect in $P$ is at least the defect
in $R$, which suffices. For an exceptional $X$ and ordinary $Y$,
$r_P(X)=r_R(X_R)=5$. The join in $R$ already spans, since the other
column support is not contained in $\{b\}$. The contribution of $Q$
to the intersection is at most $r_Q(Y_Q)$, so once again the defect
in $P$ is at least the one in $R$.

For two exceptional flats with different columns the required
defect is one. Their intersection has rank at most three. Indeed if
their row centres agree it consists of the corresponding amalgamated
row. If the centres are distinct, the grid contributes two cells
and the two rows of $Q$ meet in a single label. The join has rank
at most six, proving the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{E:planes}, given the grid construction]
It is enough to treat two summands, since truncation to rank three
at an intermediate step leaves the final truncated sum unchanged.
Take the grid of Theorem~\ref{E:grid}. Attach $Q$ by
Lemmas~\ref{E:slack} and \ref{E:amalgam}. Attach the prescribed
square of $N$ by Lemmas~\ref{E:second} and \ref{E:amalgam}.
The ground set is naturally
\[
                \Sym^2 A\ \sqcup\ (A\times B)\ \sqcup\ \Sym^2 B.
\]
The total rank is six. Each complete row is a rank-three truncation
of the direct sum of a copy of $M$ with a copy of $N$, with the
required labels. The second attachment preserves the rows already
constructed and both prescribed squares are retained as restrictions.
Conversely the square on either side is obtained by restriction,
since the side contains a basis of the truncated plane.
\end{proof}

\section[A universal mixed grid]{A rank-six grid for arbitrary pairs of planes}
\label{E:universal}
\subsection{A bounded list of rectangles}

\begin{theorem}\label{E:grid}
For every pair of finite planes $M,N$ on $A,B$, there is a matroid $R$
on $A\times B$ satisfying \textup{(G1)--(G3)} of
Section~\ref{E:glue}.
\end{theorem}

Even when a tensor product of the two planes is impossible, the
construction supplies all individual fibres. Its total rank is six.
It is a quasi-product in the sense of
\cite[Definition~2.1]{Anderson}, with a specific
description of contraction by each full fibre. That description makes
the two attachments in the preceding section possible.

We use rectangular subsets of the grid. In either coordinate $x,y$
denote points, $L,D$ denote lines, and $*$ denotes the whole side.
The symbols are local to the coordinate. For instance $xL$ means
$\{x_A\}\times L_B$, and $Lx$ means $L_A\times\{x_B\}$. A string of
rectangles separated by spaces denotes their union. In each coordinate
use the following rule on the symbols present in a given expression.
\begin{itemize}
\item Two named points are distinct, and two named lines are distinct.
\item The point $x$ belongs to each named line. The point $y$ lies
on $L$ if present and is outside $D$ if present.
\end{itemize}
The rule applies only to simultaneous occurrences in the same
coordinate of that expression. In $x*\,Lx\,Dy$ there is no restriction
on the distinct column indices $x_B,y_B$ beyond being different.

\begin{samepage}\begin{construction}
Take every instance\label{E:construction} of each expression below with the printed
capacity. Include the transpose exactly for rows marked with a plus.
Include the whole grid with capacity six.
\[
\begin{array}{cclc}
\toprule
 \text{index}&\text{capacity}&\text{expression}&\text{transpose}\\
\midrule
0 &2& xL &+\\
1 &3& x* &+\\
2 &3& xL\quad Lx&\\
3 &4& x*\quad Lx &+\\
4 &4& LL &\\
5 &4& xL\quad Lx\quad Dy &+\\
6 &5& L* &+\\
7 &5& x*\quad *x &\\
8 &5& x*\quad Lx\quad Dy &+\\
9 &5& xL\quad yD\quad Lx\quad Dy &\\
\bottomrule
\end{array}
\]
The six additional expressions have indices $10$ through $15$
in order of the corresponding plus signs. If a subset occurs
more than once, imposing all bounds is equivalent to retaining
the smallest capacity. Our finite verification considers all the
expressions, hence also a choice attaining that minimum for each
subset. Define admissibility by
\eqref{E:admissible}.
\end{construction}\end{samepage}

Two crossing fibre lines have rank at most three, since each has
rank two and they share a cell. Attaching a second vertical line at a
new column adds at most one. If the two vertical lines use the same
line on $A$, the whole rectangle $LL$ already has rank at most four.
When they use different lines on $A$, the resulting expression has
index $5$. Enlarging its central line to the whole row gives index
$8$. Attaching one more line at an end gives index $9$. Three parallel
attachments along a single line of centres are already contained in
a strip of index $6$ or its transpose.

\begin{center}
\begin{tikzpicture}[x=0.44cm,y=0.44cm]
\foreach \u/\k in {0/5,10/8,20/9}{
\begin{scope}[shift={(\u,0)}]
\draw[gray!45] (0,0) rectangle (7,6);
\foreach \t in {1,...,6}{\draw[gray!18] (\t,0)--(\t,6);}
\foreach \t in {1,...,5}{\draw[gray!18] (0,\t)--(7,\t);}
\draw[line width=1.4pt,mrink] (2,1)--(2,5);
\draw[line width=1.4pt,mrink] (5,2)--(5,4);
\ifnum\k=8
 \draw[line width=1.4pt,teal] (0,3)--(7,3);
\else
 \draw[line width=1.4pt,teal] (1,3)--(6,3);
\fi
\fill (2,3) circle (2.2pt) (5,3) circle (2.2pt);
\ifnum\k=9
 \draw[line width=1.4pt,teal] (1,5)--(4,5);
 \fill (2,5) circle (2.2pt);
\fi
\node[below] at (3.5,-0.15) {Index $\k$};
\end{scope}}
\end{tikzpicture}

\small Schematic incidence diagrams. A short segment denotes a line
in a fibre. A segment reaching both sides denotes a complete fibre.
\end{center}

\subsection{Verifying augmentation uniformly}

The verification is finite even though the number of points in
either plane is unrestricted. A test on finite projective planes
alone would overlook the case of disjoint lines.

\begin{lemma}\label{E:uniform}
Construction~\ref{E:construction} satisfies the hypotheses of
Lemma~\ref{E:cover}.
\end{lemma}
\begin{proof}
Take two expressions, allowing repetitions. Work in one coordinate.
The two together use at most four marked points and four marked lines.
The following data retain all relevant information.
\begin{enumerate}
\item Identify equal points across the two expressions. Independently
identify equal lines across them. Neither identification may merge
two symbols of the same kind from one expression.
\item Record incidences between these marked points and marked lines.
Keep the prescribed entries in each expression. Discard a matrix if
two distinct points are incident with the same two distinct lines.
\item Record every further point lying on at least two marked lines
by the set of all marked lines containing it. No pair of lines occurs
twice among the incidence sets of the points, marked or further.
Every remaining pair is allowed to be disjoint.
\end{enumerate}
Thus there are at most $4+\binom42=10$ individually recorded points.
Make a symbol for each of them, one more symbol for the remaining
points on each marked line, and a last symbol for the points outside
all lines that were not individually recorded. The latter two kinds
of symbols stand for possibly empty sets of arbitrary size. There are
at most $15$ symbols, which partition the coordinate if empty parts
are permitted.

Form the same data independently on the second side. A product of
two symbols is an atom. It represents a single cell if both entries
are individual points. All given rectangles are unions of atoms.
We retain all formal atoms, including ones that could be empty. A cover
proved with these formal atoms descends to a cover of the actual grid
by replacing every symbol by its indicated set. In particular only
products of individual points can be charged as single cells.

The test uses only blocks built using the recorded individual points,
the marked lines and the full sides. Every such block is available on
the original planes for the pattern that produced the data. Given
$X,Y$ of capacities $a,b$, discard disjoint or nested pairs of formal
blocks. Otherwise use $H$ of minimum capacity among the available
blocks containing $X\cup Y$. This family always includes the full grid.
Test whether the formal intersection $S$ can be covered at cost at most
$a+b-c(H)$. Here are details of the finite enumeration.

\smallskip
\noindent\textbf{One-coordinate patterns.}
For each of the point and line identifications, number the first
expression's symbols in the role order $(x,y)$ and $(L,D)$. Map the
second expression's symbols injectively into these numbers or fresh
consecutive numbers, numbering fresh ones in order of first use.
For each admissible bit assignment to the still free entries of the
incidence matrix, form the set $T$ of pairs of marked lines without
an already assigned intersection. Enumerate the extra points as follows.
\begin{quote}\small\ttfamily
Complete(T, extra)\\
\hspace*{1em}if T empty, emit extra and return\\
\hspace*{1em}p = first pair in T\\
\hspace*{1em}Complete(T minus \{p\}, extra)\\
\hspace*{1em}for each subset J of lines containing both members of p\\
\hspace*{2em}U = all two-element subsets of J\\
\hspace*{2em}if U contained in T\\
\hspace*{3em}Complete(T minus U, extra with J appended)
\end{quote}
The first recursive call allows a missing intersection. Every other
call introduces a point on exactly the lines in $J$, using up precisely
the pairs in $U$. In an actual plane the first remaining pair either
has no intersection or determines that unique $J$. This proves
exhaustiveness by induction on $|T|$. The enumeration can safely
include patterns lacking a realisation.

\smallskip
\noindent\textbf{The two-coordinate test.}
For each pair of indices $0\le i\le j<16$, loop over the Cartesian
product of the two lists of one-coordinate patterns. Instantiate the
two expressions. To build the auxiliary block list $\mathcal B$, try
each of the sixteen expressions with all injective choices of recorded
points and all injective choices of marked lines on each side. Keep
exactly the choices obeying the incidence rule. Also add the whole
grid. With $D_0$ the set of single-cell atoms, use the following
recursion on sets of formal atoms.
\begin{quote}\small\ttfamily
Feasible(S,u)\\
\hspace*{1em}if S empty return true\\
\hspace*{1em}if u <= 0 return false\\
\hspace*{1em}if S contained in D0 and size(S) <= u return true\\
\hspace*{1em}e = any atom of S\\
\hspace*{1em}if e in D0 and Feasible(S minus \{e\},u-1) return true\\
\hspace*{1em}for C in B containing e with c(C) <= u\\
\hspace*{2em}if Feasible(S minus C,u-c(C)) return true\\
\hspace*{1em}return false
\end{quote}
Only nonnegative budgets are passed in recursive calls. In the initial
call $S$ is nonempty. Each successful branch is a certificate of a
cover, by induction on $|S|$.

The total pattern counts by smaller index $i$, summed over $j\ge i$,
are as follows.
\[
\begin{array}{c|rrrrrrrr}
 i&0&1&2&3&4&5&6&7\\ \hline
 \text{count}&185&40&1043&323&242&5428&37&83\\[2pt]
 i&8&9&10&11&12&13&14&15\\ \hline
 \text{count}&2822&28735&52&15&116&1464&10&329
\end{array}
\]
The largest one-coordinate list has $154$ patterns. There are
$40\,924$ two-coordinate tests. Of these, $17\,382$ pairs are
disjoint or nested, and $20\,120$ more have
$S\subseteq D_0$ and $|S|\le a+b-6$. In this last case use the
full grid immediately. For the remaining $3422$ cases the programs
\texttt{patterns.py} and \texttt{audit\_patterns.py} give the same
counts, displayed below. The former uses bit sets. The latter uses
sets of ordered pairs and enumerates extra intersection points by
families of cliques with pairwise disjoint edge sets on the marked
lines.
\[
\begin{array}{c|rrrr}
 c(H)&3&4&5&6\\\hline
 \text{successful covers}&3&19&315&3085\\
 \text{failures}&0&0&0&0
\end{array}
\]
These exhaust all tests. If two formal blocks are nested or disjoint,
their actual images are also nested or disjoint. All other pairs have
the required covers. This proves the lemma.
\end{proof}

\subsection{Contraction by an entire fibre}

We next check the conditions of Section~\ref{E:glue} without further
enumeration. The capacities are upper bounds and do not imply equality
without an independence argument.

\begin{lemma}\label{E:projection}
The matroid in Construction~\ref{E:construction} has rank six,
its rows and columns have their prescribed matroids, and its
contractions satisfy \textup{(G2)--(G3)}.
\end{lemma}
\begin{proof}
The only bounds affecting pairs and triples are the capacity-two
bounds. These are exactly the fibre lines. The entire fibre has
capacity three, so each fibre has its stated matroid.

Fix $a\in A$ and project every cell $(u,v)$ off $V_a$ to
$(au,v)$, writing $au$ for the line through the two points.
On this set of classes take the simple rank-three matroid $J$ in
which a triple is collinear precisely when it has one coordinate
constant. This is a plane since the proposed lines have pairwise
intersections of size at most one, and there is a triple with both
coordinates varying. Indeed there are at least two lines through
$a$ and at least three columns.

Two cells in a class are parallel after contraction, by a column line,
unless they become loops. A fixed first coordinate has rank at most
two in the contraction, by the strip of capacity five. The same
holds for a fixed column, by the union of the full row and column.
It remains to prove the reverse inequalities. For a block $C$ let
$t$ be the row rank of $C\cap V_a$, and $j$ the rank in $J$ of
the projection of $C\setminus V_a$. We claim
\begin{equation}\label{E:cost}
                          t+j\le c(C).
\end{equation}
Here are all cases, with the row coordinate always first.
\begin{itemize}
\item A horizontal line either lies in $V_a$ or projects into a single
row. A vertical line meeting $V_a$ projects to a single point, and
one avoiding it projects into a column. A whole fibre obeys the same
estimate with capacity three, since a full column meets $V_a$ in one
point and projects into a column.
\item In $xL\,Lx$, the central row gives $t=2$ and $j\le1$.
A different row with $t=1$ lies on the vertical line of centres, so
both segments project into the same row. If $t=0$ the claim follows
from $j\le3$.
\item At capacity four only $t\ge2$ needs checking. For $x*\,Lx$
the central row gives $(t,j)=(3,1)$. For its transpose the marked
row gives $t=2$ and a projected column. For $LL$ a meeting row
gives $t=2$ and a projected row.
\item In $xL\,Lx\,Dy$ with $a=x_A$, two vertical sections project
to two points, and the row intersection has rank two. Any other
row meets at most one section. In the transpose $Lx\,xL\,yD$ the
two special rows meet in rank two each. When either is contracted,
the other horizontal section and the remaining vertical section
project into the same row, because the two special indices lie on
$L_A$.
\item At capacity five only a spanning row intersection needs checking.
For $L*$ such a projection is contained in one row. For $*L$ each row
meets in rank two. In $x*\,*x$ contraction at the centre leaves a
column. In $x*\,Lx\,Dy$ it leaves at most two points. In its transpose
each row meets in rank at most two. The same holds for the final
expression $xL\,yD\,Lx\,Dy$. At its two marked rows the vertical
contributions lie on the indicated horizontal lines. Every other row
meets only the vertical pieces. The full grid satisfies
\eqref{E:cost} since $t,j\le3$.
\end{itemize}

Take a basis on $V_a$ and representatives of any independent set
of $J$ away from that row. The union satisfies every bound by
\eqref{E:cost}. Thus no class becomes a loop and the contraction
has precisely the claimed parallel classes and simplification.
In particular a basis of $J$ gives a six-element independent set.
The full grid bound gives equality. Transposition proves the remaining
claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{E:grid}]
The bounds define a matroid by Lemmas~\ref{E:cover} and
\ref{E:uniform}. Its ranks and contractions are those established in
Lemma~\ref{E:projection}.
\end{proof}

\section[Weak order and the lines of a plane]{Greatest extensions and the hypergraph of collinear triples}
\label{E:order}
\subsection{The greatest extension of prescribed squares}

Write $\mathcal S(M)$ for the finite poset of ordinary symmetric
squares of $M$ on the given labels, using the weak order
$P\le Q$ when every independent set of $P$ is independent in $Q$.
Equivalently, the rank of every subset in $P$ is at most its rank
in $Q$. We distinguish a greatest element from a maximal element.
A finite nonempty poset with exactly one maximal element has a
greatest element.

Mason's question on greatest elements \cite[pp.~519--520]{Mason}
was formulated for full-rank powers by Jackson and Tanigawa
\cite[Section~7.2, Question~7.1]{JT}. Their Theorems~2.1
and~2.3 distinguish multilinearity, flat conditions and full
rank in different degrees. Huang, Wang and Wang
\cite[Theorem~1.1]{HWW} give examples in ranks at least fourteen
with disconnected weak orders simultaneously for several kinds of
products and powers. We refer to version 2 of that preprint.
Its simultaneous theorem supersedes a different formulation in
version 1. Our argument uses neither result. It describes the
effect of separating a plane into blocks with no collinear triple
crossing the partition.

\begin{lemma}[Greatest mixed restriction]\label{E:mixgreat}
Among rank-six matroids on $A\times B$ having the prescribed plane
fibres and in which every strip $L\times B$ or $A\times L$ over
a line has rank at most five, the mixed grid of
Construction~\ref{E:construction} is greatest.
\end{lemma}
\begin{proof}
Each bound of the construction is necessary. The first two come
from the fibres. Crossing lines, a row meeting a vertical line and
a full row meeting a full column have ranks bounded by the two ranks
added together minus one. A rectangle on two lines is spanned by
the product of two pairs, by substitution. A strip has the assumed
bound. In expressions $5,8$ the two vertical lines each meet the
starting horizontal piece and add at most one each. In expression $9$
start with the horizontal line in row $x_A$, then add the two
vertical lines, and last the horizontal line in row $y_A$. Each
meets a preceding piece and adds at most one. These arguments apply
to both orientations. Thus every independent set satisfies every
capacity. Theorem~\ref{E:grid} and the contraction rules show that
the constructed matroid itself belongs to the family.
\end{proof}

Let $M\boxplus N$ denote the rank-three truncation of a direct sum
of matroids of rank at most three when the sum has rank at least
three. The following theorem identifies a greatest element even when
no greatest square of an individual part is assumed. The restriction map
is denoted by $\pi$.

\begin{theorem}[Right adjoint to restriction]\label{E:right}
For planes $M,N$ the map
\[
 \pi:\mathcal S(M\boxplus N)\longrightarrow
                      \mathcal S(M)\times\mathcal S(N)
\]
has an order-preserving section $G$ satisfying
\begin{equation}\label{E:adjunction}
        W\le G(Q_A,Q_B)
       \quad\Longleftrightarrow\quad
               \pi(W)\le (Q_A,Q_B).
\end{equation}
In particular, each fibre of $\pi$ has a greatest element. It is
given by the two minima in Section~\ref{E:glue}.
\end{theorem}
\begin{proof}
First note the following rank bound. In any ambient matroid let
$C,D$ be disjoint restrictions, and let $V\subseteq C$, $U\subseteq D$
span the same flat of rank $h$. For $X\subseteq C, Y\subseteq D$,
submodularity on the two closures gives
\begin{equation}\label{E:upper}
       r(X\cup Y)\le r(X\cup V)+r(Y\cup U)-h .
\end{equation}
This estimate is also valid with an upper bound on each of the two
ranks on the right.

In any square $W$ of $M\boxplus N$, the mixed part $A B$ spans
the entirety of $W$, because $B$ spans in each $A$-row, and $A$
spans in every row. For the same reason $aB$ and $aA$ have the same
closure for every $a\in A$. Taking unions over $a\in I$ gives a
common span of rank $h(I)$, by the pure square on $A$. This proves
the strip bounds, and the argument is symmetric in the two sides.
By Lemma~\ref{E:mixgreat} the mixed restriction of $W$ is bounded
above by $R$.

Suppose $\pi(W)\le(Q_A,Q_B)$. Apply \eqref{E:upper} first to
the mixed part and the first pure square with the common span just
described. Minimise over $I$ to bound the restriction on their union
by the first amalgamation $P$. Next the columns in $A B$ and their
counterparts in $B^2$ have identical spans in $W$ for every index
flat of $N$. Apply \eqref{E:upper} a second time. Using the first
bound and $Q_B$ gives $W\le G(Q_A,Q_B)$ as claimed. The reverse
implication follows by restriction. The two minima preserve the weak
order in their inputs, and the construction preserves the input
restrictions themselves.
\end{proof}

Thus the result does not depend on the order of the two attachments.
For more than two planes, successive applications of
\eqref{E:adjunction} give exactly the same comparison with the
product of all the input posets, for any order and parenthesisation.
Uniqueness of a greatest extension gives equality of the resulting
labelled squares.

\subsection{Adding a free point}

To reduce to the components of the collinear triples we need to
handle parts of rank one and two. We first show how to add a point
on no old line. This also gives a separate proof for arbitrarily many
such points, independent of the grid enumeration.

\begin{proposition}\label{E:free}
Let $M$ be a plane on $A$ and let $M+p$ be its free extension of rank
three. Restriction $\mathcal S(M+p)\to\mathcal S(M)$ has an
order-preserving right inverse satisfying \eqref{E:adjunction}
with just the one input.
\end{proposition}
\begin{proof}
Fix $Q\in\mathcal S(M)$. For $X\subseteq \Sym^2 A$ and
$Y\subseteq A$ first define
\begin{equation}\label{E:freeformula}
 f(X\cup pY)=
 \min_{I\text{ flat of }M}\big\{
   r_Q(X\cup IA)+r_M(Y\cup I)-r_M(I)\big\}.
\end{equation}
This is normalised, monotone with unit increments and restricts to
$Q$ and $M$ on the respective parts, since $r_Q(IA)\ge r_M(I)$.
Its total rank is six, using $I=A$.

To check submodularity choose minimising flats $I,J$ for two input
sets. If $I,J$ form a modular pair in $M$, the union and intersection
choices $I\vee J,I\cap J$ work as in Lemma~\ref{E:amalgam}, by
separate submodularity in $Q$ and $M$. The only remaining case is
two disjoint lines. If either input has rank six, monotonicity and
the total bound suffice. Otherwise both values are five since
$r_Q(IA)=r_Q(JA)=5$. The first input then has its old part inside
$IA$ and its new indices in $I$. The second is confined in the same
way using $J$. Their intersection lies entirely in $IA\cap JA$ of rank
at most four, by submodularity and the fact that the two hyperplanes
span. The union has rank at most six. This proves the required
inequality $5+5\ge4+6$ in the last case.

For $X$ in an old row $aA$, the rank of $X\cup\{pa\}$ is
$\min\{r_Q(X)+1,3\}$. The empty index and $\{a\}$ give these
two bounds in \eqref{E:freeformula}, and any nonempty index costs
at least three. The $p$-row already contains a copy of $M$.
Adjoin $p^2$ freely in the span of $pA$. Explicitly for a set $Z$
of the existing points put
\[
 f'(Z\cup\{p^2\})=\min\{f(Z)+1,f(Z\cup pA)\},\qquad f'(Z)=f(Z).
\]
This is the principal extension rank formula. To check submodularity,
when both sets contain $p^2$ and the two minima use different terms,
use the term containing $pA$ on the union and the other term on the
intersection. Equal choices follow from submodularity of $f$.
When just one contains $p^2$, use the same choice on the union as on
that set, and monotonicity on the intersection. Unit increments and
monotonicity follow from the formula. On $pA$ this adds the required
free point. The old rows are unchanged in this step.

In every competing square the span of $IA$ contains $pI$ by the
old row conditions. Submodularity therefore bounds each rank before
adjoining $p^2$ by \eqref{E:freeformula}, using the actual pure square
or any weak upper bound for it. Finally $p^2$ has to be spanned by
$pA$. The principal extension formula gives the largest permitted
rank on each remaining subset. This proves the comparison and the
claim.
\end{proof}

\subsection{The hypergraph of collinear triples}

For a plane $M$ let $\mathcal H(M)$ be the hypergraph on its points
with one edge for every dependent triple. A point lying on no
three-point or longer line is an isolated vertex. Components are
defined by paths of intersecting hyperedges, including singleton
components. They need not be the connected components of the
matroid. In fact $\EX$ is $3$-connected and its hypergraph has two
components.

\begin{theorem}[Component formula]\label{E:components}
Let $A_1,\ldots,A_s$ be any partition of a plane $M$ such that every
dependent triple is contained in a single part. Write $M_i=M|A_i$.
Restriction gives an order-preserving surjection
\[
        \pi:\mathcal S(M)\longrightarrow\prod_i\mathcal S(M_i)
\]
with a section $G$ satisfying $W\le G(\mathbf Q)$ if and only if
$\pi(W)\le\mathbf Q$. This applies in particular to the components
of $\mathcal H(M)$.
\end{theorem}
\begin{proof}
The ranks of all triples, together with simplicity and total rank,
show that $M$ is the truncated sum of the $M_i$. If necessary add
$3-r(M_i)$ fresh coloops to each $M_i$ before taking this truncated
sum. Denote the completed parts by $\widehat M_i$. In the resulting
plane each of the added points is free, in any order, since no
dependent triple contains one of them.

For any matroid $K$ and a new coloop $e$, a square of $K\oplus e$
must be the direct sum of a square of $K$, a copy of $K$ on $eE(K)$,
and the singleton $e^2$. The respective block ranks sum to the full
rank and the row conditions determine the latter two summands.
Conversely this direct sum is a square by inspection. Iterating gives
a unique order-preserving completion of every prescribed input
$\mathbf Q$ to the $\widehat M_i$. Use Theorem~\ref{E:right} on all
completed planes and delete the products containing added points.
This gives the required section. For the upper bound on a competitor
$W$ with $\pi(W)\le\mathbf Q$, first extend $W$ by the free points
using Proposition~\ref{E:free}. Its restrictions on the completed
parts are the unique coloop completions of $\pi(W)$. They are
dominated by the coloop completions of $\mathbf Q$, by monotonicity
of direct sum. Hence the upper bound on the completed sum descends
upon deletion.
\end{proof}

\begin{corollary}\label{E:orders}
For the partition of Theorem~\ref{E:components}, the following hold.
\begin{enumerate}
\item The maximal elements of $\mathcal S(M)$ correspond bijectively
to tuples of maximal elements of the factor posets. A greatest square
exists exactly when each part has one.
\item Connected components of the undirected Hasse diagram correspond
bijectively to tuples of connected components of the factors.
\item Each nonempty fibre has a contractible order complex. The order
complex of $\mathcal S(M)$ deformation retracts onto the copy of the
order complex of the product poset given by $G$.
\end{enumerate}
\end{corollary}
\begin{proof}
Write $C=G\pi$. Then $C$ is order-preserving, $C^2=C$ and $W\le C(W)$.
Every maximal element is fixed and is maximal in the image. Conversely,
if a fixed element admits a strictly larger element, applying $C$ to
that element gives a strictly larger fixed element. The maximal
elements of a product are precisely the tuples of maximal elements.
For connectivity one may use all comparable pairs as edges, since a
comparison in a finite poset refines to a sequence of covers.
The maps $\pi,G$ preserve comparisons and every point is comparable
to its image under $C$. This proves the connectivity assertion.

The order complex has the finite chains for simplices. A greatest
element makes it a cone, proving the fibre assertion. Remove nonfixed
elements one at a time, always choosing one maximal among the remaining
nonfixed elements. At such a point $w$ every remaining $v>w$ is
fixed, so $C(w)\le C(v)=v$. Since $C(w)>w$, one can move the vertex
$w$ linearly to $C(w)$, fixing the other vertices. Every simplex
containing $w$ lies together with $C(w)$ in a simplex. The successive
moves give the claimed deformation retraction.
\end{proof}

In particular, given two tuples of squares of the parts,
there is a square whose restrictions dominate both tuples if and
only if the two squares in each part have a common upper bound.
The argument leaves minimal squares undetermined. The inequalities defining $G$ bound competing
extensions only from above.

\begin{corollary}\label{E:exminor}
If a simple rank-three matroid has no square but every proper
restriction has one, its hypergraph of collinear triples is connected.
In particular every simple rank-three excluded minor for ordinary
squares has this property.
\end{corollary}
\begin{proof}
If the hypergraph were disconnected, its components would be proper
restrictions. Theorem~\ref{E:components} gives a square, a contradiction.
\end{proof}

\begin{example}[Lines and isolated points]\label{E:lines}
Suppose every point is on at most one line of size at least three.
Then $\mathcal H(M)$ has components of rank at most two and $M$ has
a greatest square. Indeed each simple rank-two factor has a greatest
square with the single bound of three on total size and the bound of two
on each row. Lemma~\ref{E:cover} applies since two rows meet in a single
point. The rank is three by the monomials on a basis. This rank-two
conclusion is also discussed by Jackson and Tanigawa
\cite[Section~7.2]{JT}.

For the uniform plane $U_{3,n}$ the greatest square has the especially
simple description
\[
 |I|\le6,\quad |I\cap aE|\le3,\quad
        |I\cap(aE\cup bE)|\le5\quad(a\ne b).
\]
Necessity follows from the ranks of rows. For sufficiency two rows
use their union as containing block. A row and a nonincident pair of
rows meet in two points. Two pairs with disjoint index sets meet in
four points, and pairs sharing one index meet in a row and one more
point. The latter intersection costs at most four. These are precisely
the tests of Lemma~\ref{E:cover}. The six monomials of a basis are
admissible and all row triples are independent. This direct calculation
uses diagonal labels throughout. For the related maximality problem
on the edges of a complete graph without diagonal labels see
Cruickshank, Jackson, Jord\'an and Tanigawa
\cite[Theorem~5.26, Conjecture~5.27]{CJrig}.
\end{example}

\subsection{An algorithmic consequence}

When the input is a list of collinear triples, the preceding results
yield a decision procedure with a parameter smaller than the number
of points in many examples. Let $t$ be the maximum size of a component
of $\mathcal H(M)$. On each component with $m$ points one can enumerate
subfamilies of the candidate bases on at most $\binom{m+1}{2}$ labels
of rank at most six. There are at most $2^{O(m^{12})}$ such families.
Check the basis exchange axioms, then check total rank and each row.
The whole problem therefore takes time at most
\[
                       2^{O(t^{12})}\,|E(M)|^{O(1)}
\]
for either existence or existence of a greatest square. The second
test compares the admissible families within each component. No
efficiency of the search within one component is intended.

For a prescribed tuple one can also evaluate the greatest extension
without enumerating all extensions. In each binary gluing,
\eqref{E:min} has at most $2+|A|+\binom{|A|}{2}$ terms. The rank
of a subset in the grid can be computed greedily by accepting cells
provided all capacities remain valid. A direct enumeration of the
sixteen expressions is polynomial in the plane sizes. A naive
recursive use of minima need not yield a polynomial bound for a
long sequence of gluings. Instead materialise the bases of each
intermediate square. There are only $O(n^{12})$ candidates when the
total number of points, including completions, is $O(n)$. A rank query
can be answered by maximising the size of the intersection with a
stored basis. Thus after the small component problems have been solved,
constructing the greatest extension is polynomial in the total number
of points. This bound concerns a rank-three input and degree two.

\section[Three excluded minors]{Three obstructions with every proper minor representable}
\label{E:minor}
\subsection{Two planes with a marked point}

A disjoint pair of restrictions is convenient for the general theory.
It is possible to save one point, at the cost of leaving the scope of
Theorem~\ref{E:planes}. Keep the binary numbering of the two planes
in Section~\ref{E:main}. For $i\in\{1,3\}$ identify point $1$ of
the Fano plane with point $i$ of the non-Fano plane. Denote the
resulting label by $o$. On the thirteen points take as dependent
triples precisely the old dependent triples. Write $H_i$ for the
simple rank-three matroid so obtained. This definition gives a plane
because any two distinct listed triples intersect in at most one
point. To see the basis exchange axiom directly, a fixed pair of
points is contained in a unique line, obtained by completing to a
listed triple if one exists. A basis cannot be contained in that
line, so some point of any second basis completes the pair to a basis.

The two choices exhaust the marked-point types. On the Fano side
the invertible binary linear maps are transitive. On the non-Fano
side the permutations of the four points $\{1,2,4,7\}$ induce
permutations of the three partitions of those four points into pairs.
The other three points label these partitions, each incident with
the two pairs it represents. Consequently there are two orbits,
distinguished by participation in three or two nontrivial lines.
In $H_1$ the identified point is on six such lines, whereas in $H_3$
it is on five. All other points are on at most three, so the two
planes are nonisomorphic.

\begin{samepage}\begin{theorem}\label{E:three}
Each of $\EX,H_1,H_3$ is a simple $3$-connected plane admitting
an ordinary symmetric square. Each has the following properties.
\begin{enumerate}
\item No ordered tensor power of any degree $d\ge2$ exists.
\item No ordinary symmetric power of any degree $d\ge3$ exists.
\item No symmetric square of the plane itself admits a symmetric
square.
\item Every proper minor is representable over a field.
\end{enumerate}
Thus each is an excluded minor for tensor powers in every fixed
degree at least two, ordinary symmetric powers in every fixed degree
at least three, and the existence of two successive squares.
\end{theorem}\end{samepage}

The assertion about two successive squares is a separate assertion
about a choice of a square followed by another choice. Even though
the labels of the second square have total degree four in the
original points, they retain their grouping into pairs. The next
observation treats that issue directly.

\begin{lemma}\label{E:iterated}
Suppose $M$ has a Fano restriction $F$ and an ordinary symmetric
square $Q$. If $Q$ has an ordinary symmetric square, then $F$ has
a tensor product with $M$.
\end{lemma}
\begin{proof}
Choose $a\in F$ and a basis $a,b,c$ of $F$. Extend this basis to
$B$ of $M$. In $Q$ the diagonal $D=\{xx:x\in F\}$ is a copy of
$F$ by Theorem~\ref{E:fano}, and $aE(M)$ is a copy of $M$.
Their bases $\{aa,bb,cc\}$ and $aB$ have exactly one label in
common. Their union is independent because it belongs to the
monomial basis of $Q$. Extend the union to a basis of $Q$.
In its square the $3r(M)$ products of the two displayed bases are
distinct basis monomials. The full rectangle with labels $(xx)(ay)$
has its two families of fibres by multiplication. Its rank is exactly
$3r(M)$ by substitution and the independent set just found.
This proves the box rule. The same argument works after deleting and
restoring loops.
\end{proof}

\begin{corollary}\label{E:local}
A matroid containing both a Fano restriction and a non-Fano restriction
cannot admit an ordinary symmetric cube or two successive squares.
There is no condition on the intersection of the two restrictions.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{E:cube} or Lemma~\ref{E:iterated}, restrict the
other coordinate to the non-Fano plane, and use Lemma~\ref{E:eight}.
\end{proof}

In fact a non-Fano \emph{minor} in the second position suffices.
For clarity, if $T$ is a product of $K$ and $M$ and $C\subseteq E(M)$,
contract $E(K)\times C$. For a box $X\times Y$ choose a basis of
$X$ and extend it to a basis of $K$. On this basis the full rows are
skew by the box rule, and substitution gives
\[
\begin{split}
 r_T\big((E(K)\times C)\cup (X\times Y)\big)
   &=(r(K)-r_K(X))r_M(C)\\
   &\quad +r_K(X)r_M(C\cup Y).
\end{split}
\]
Subtract the rank of the contracted set. Deletion is restriction.
This is the product minor operation of
\cite[Proposition~2.7]{Anderson}.

We give the minor-closure details for the three classes in
Theorem~\ref{E:three}. In a product of several factors, to contract
$C$ in the last factor contract all tuples ending in $C$. For any
box, extend bases of its first factors to bases of those factors.
The full last-coordinate fibres over tuples of these extended bases
form a direct sum, by the box ranks. For tuples from the original
bases take the union of $C$ with the last side of the box, and for
the other tuples take $C$ alone. These parts span both the box and
the contracted set by substitution. Subtracting the rank of the
latter gives the required box rule in the contraction. Applying this
to the same minor in all factors proves minor closure for ordered
powers.

For ordinary powers use \cite[Theorem~2.20]{Anderson}. For two
successive squares we need the fact that a square of a minor can
be taken as a minor of the given square. Here is the argument for a
single contraction. If $c$ is a nonloop, contract the whole row
$cE$ and keep pairs on $E\setminus\{c\}$. The rank drops from
$\binom{r+1}{2}$ to $\binom{r}{2}$. For each $x$ independent of $c$,
the $x$-row first contracts $xc$ and thus gives $M/c$. Contracting
the rest of $cE$ cannot decrease its rank further, since a basis of
$M$ containing $c,x$ supplies $r-1$ independent monomials of the
$x$-row disjoint from the basis of $cE$. By submodularity, a
contraction with no rank loss on that whole row preserves all
its subset ranks. If $x$ is parallel to $c$ its entire row becomes
loops. Deletion uses restriction to the surviving pairs, where a
basis extends to one of $M$. Contracting a loop is deletion.
Perform the corresponding minor operations first on the prescribed
square and then on its square. This proves minor closure also for
the successive-square class.

\subsection{A reproducible certificate for the marked planes}

\begin{proposition}\label{E:thirteen}
Both $H_1$ and $H_3$ have an ordinary symmetric square.
\end{proposition}
\begin{proof}
We use Lemma~\ref{E:cover} again. Here are the certificate specification
and the checks. Use letters $\mathtt{a}$ to $\mathtt{m}$, assigning
the first seven in order to the Fano plane, with $\mathtt{a}=o$.
Put $\mathtt{a}$ at position $i$ of the other plane and fill the
remaining positions in increasing order from $\mathtt{h}$ through
$\mathtt{m}$. The two supplementary lists
\texttt{certificate10.tsv} and \texttt{certificate11.tsv} refer
respectively to $i=1$ and $i=3$. They use the block encoding of
Appendix~\ref{E:data}. The verifier \texttt{verify13.py}
takes arguments $0$ and $1$, respectively, for these cases. A deterministic recipe for recovering these
lists without the supplementary files is given in
Appendix~\ref{E:generators}.

On either side enumerate the permutations preserving the triples
of that side and fixing $o$. Take the product of the resulting
groups, of orders $24\cdot6=144$ and $24\cdot8=192$, respectively.
Expand each orbit of blocks and include the whole set of $91$ pairs
at capacity six. The following counts use each block only once.
\[
\begin{array}{l|rrrr|r}
 \text{capacity}&2&3&4&5&\text{sum}\\\hline
 H_1\text{ representatives}&27&65&143&236&471\\
 H_1\text{ blocks}&186&734&2709&9043&12672\\
 H_3\text{ representatives}&27&57&125&192&401\\
 H_3\text{ blocks}&186&725&2519&8322&11752
\end{array}
\]
The sums in this table exclude the whole set. Run the test of
Proposition~\ref{E:rank6} on every least-code representative against
every block including the whole set. Here are the totals.
\[
\begin{array}{l|rr}
 &H_1&H_3\\\hline
 \text{all pairs}&5\,968\,983&4\,712\,953\\
 \text{disjoint or nested}&2\,305\,018&1\,898\,800\\
 \text{first cardinality test}&3\,318\,766&2\,518\,306\\
 \text{further successful covers}&345\,199&295\,847\\
 \text{failures}&0&0
\end{array}
\]
For each row check all $\binom{13}3$ triples against the
capacity-two blocks. Each such block has size three, and the test
gives exactly the prescribed thirteen dependent triples per row.
The rows have capacity three. The monomials on
$\mathtt{a},\mathtt{b},\mathtt{d}$ obey every bound. As in
Proposition~\ref{E:rank6} this proves the required rank and
fibre conditions.
\end{proof}

\subsection{All proper minors}

\begin{lemma}\label{E:delete}
Every proper minor of $\EX,H_1,H_3$ is representable over a field.
\end{lemma}
\begin{proof}
A contraction by a nonloop reduces the rank to at most two, so it
suffices to treat one-point deletions. A deletion in the Fano plane
is rationally representable. By transitivity, delete point $3$.
The zero-one columns over the rationals then give exactly the desired
triples, since the only lost line would have been $356$.
This works with the rational non-Fano plane as the other side.

Every deletion in the non-Fano plane has a representation over
an infinite field of characteristic two. If the deleted point lies
in $\{3,5,6\}$ use the binary columns. Otherwise by symmetry delete
point $7$. With $u,v,w$ independent use the following columns for
$1,2,4,3,5,6$ in order,
\[
               u,\quad v,\quad w,\quad
               u+v,\quad u+w,\quad v+t w ,
\]
where $t$ is transcendental over $\FF_2$. The intended lines
$123,145,246$ remain. Each triple consisting of two basis columns
and a side point has the prescribed incidence by support. Each
triple consisting of one basis column and two different side points
is independent by projection off that basis column. The three side
points have determinant nonzero since $t\ne1$. This representation
works with the binary Fano plane on the other side. If the shared
point itself is deleted, one may use the rational representations
on both remaining sides.

It remains to place the two represented configurations in a common
projective plane without creating a new collinear triple. When a
point is shared, first identify it and move one configuration by an
invertible linear map preserving that point projectively. When none
is shared, allow every invertible map. Any unwanted coincidence or
new collinearity imposes a proper polynomial condition. For example
a single moved point distinct from the marked point can be moved off
any given line. For a moved pair and a stationary point distinct
from the marked point use the inverse transformation to move the
stationary point off the pair's line. Triples involving the marked
point and one other point of each side are covered by the first
case. The matrices preserving a fixed projective point are the
nonsingular members of a linear space of matrices. A finite product
of the resulting nonzero polynomials and the determinant does not
vanish identically over an infinite field. Thus all undesired
incidences can be avoided at once.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{E:three}]
The connectivity argument of Section~\ref{E:main} applies to all
three planes. The squares are given by Theorem~\ref{E:sep} and
Proposition~\ref{E:thirteen}. In every case both plane restrictions
survive, so Lemma~\ref{E:eight} applies to the ordered square and
Corollary~\ref{E:local} applies to the cube and the next successive
square. Fixing extra factors excludes all indicated higher degrees.
By Lemma~\ref{E:delete}, all proper minors have field representations.
Products of forms and ordinary tensor products of columns then give
all the required operations, including arbitrarily many successive
squares.
\end{proof}

These examples are also excluded minors for field representability.
Their failure to be field-representable follows directly from their
lack of a tensor square. The nonrepresentability statement alone
would not prove the tensor or square assertions.

\subsection{Limits of the construction}

For comparison, consider identifying two different points across the
planes. After relabelling the Fano side, the pair on the non-Fano side
has zero, one or two members of $\{3,5,6\}$. The generating procedure in Appendix~\ref{E:generators}, with the line through the common points completed on both
sides, does not yield a certificate in any of those three cases.
In the attempted level-five merges, a set containing two complete
rows acquires a product of two points outside their line. Such a
product spans the entire square with those rows. The attempted
rank bound is thereby impossible. This failure concerns the seeded
choices of lower relations and the particular enlargement rule.
It does not exclude other squares. We do not assert minimality of
thirteen among all separations.

\section[Ordered lifts in small rank]{Ordered lifts and the cost of separating slots}
\label{E:lift}
\subsection{An order-forgetting map}

There are two different existence questions. Given a symmetric square
of $M$, one can ask whether $M$ has any tensor square. One can also
ask for a tensor square that remembers the \emph{specified} symmetric
square through a quotient. The first question already has a negative
answer in rank three. We give a positive answer to the second question
below that rank, including an extremal assertion.

For every finite label set $A$ let
\[
          \mu:A\times A\longrightarrow\Sym^2 A,\qquad (a,b)\mapsto ab.
\]
Given a square $Q$, its pullback $\mu^*Q$ gives a set of cells $S$
rank $r_Q(\mu(S))$. Equivalently, each off-diagonal point has two
parallel copies. Say that $T$ is an \emph{ordered lift} of $Q$ when
$T$ is a tensor square of the original matroid and $\mu^*Q$ is a
quotient of $T$. We use the flat definition of a quotient on the
same ground set. It requires every flat of $\mu^*Q$ to be a flat
of $T$. Equivalently, the inverse image under $\mu$ of each flat of
$Q$ must be a flat in $T$. This is one form of the relationship
asked about by Anderson \cite[Question~2.26]{Anderson}.

\begin{theorem}\label{E:ranktwo}
Every prescribed ordinary symmetric square of a matroid of rank at
most two has an ordered lift. Among all such lifts it has a greatest
one in the weak order. In rank two the quotient has rank difference
one.
\end{theorem}

\subsubsection{The simple case}

Let $M=U_{2,n}$ with $n\ge2$. For each point $i$ the $Q$-row $iA$
spans a line. Distinct such lines span rank three since $i,j$
are a basis of $M$. If two unordered labels $ij,kl$ are parallel
and have a common letter, they coincide by the row condition.
If they have no common letter, the point represented by them is in
the intersection of the lines at $i,k$, which contains $ik$ and has
rank one. This contradicts independence of $ij,ik$ in the row at
$i$. This argument also covers squares of a single letter. Thus $Q$
is simple. The basic line at $i$ contains precisely the row $iA$. Indeed, a point with another letter $k$ on that line would also be on the
line at $k$, forcing it to be $ik$.

Write $R_i$ for the ordered row at $i$, and $C_j$ for the ordered
column at $j$. A matching in the ordered grid meets each row and each
column at most once. Every nonbasic line $L$ of $Q$ has
$\mu^{-1}(L)$ a matching, since two cells in the same row or column
would force $L$ to be basic.

\begin{construction}
On the ordered grid\label{E:ordered} take the following bounds.
\[
\begin{array}{c|l}
\text{capacity}&\text{sets}\\ \hline
2 & R_i,\ C_j\\
3 & R_i\cup C_j\quad\text{for all }i,j\\
3 & \mu^{-1}(L)\quad\text{for every nonbasic line }L\\
4 & A\times A
\end{array}
\]
The capacity-three bound on a matching of size two is harmless
and may be omitted.
\end{construction}

\begin{lemma}\label{E:liftbounds}
The construction gives a tensor square of $U_{2,n}$.
\end{lemma}
\begin{proof}
We check the intersection test of Lemma~\ref{E:cover}. A crossing
row and column are covered together by their union of capacity three.
A row or column meets a capacity-three block in at most one cell
unless it is contained in that block. Two distinct crosses with the
same horizontal or vertical arm meet in that arm, of cost two.
With no common arm they meet in at most two cells. A matching meets
a cross in at most two cells. Finally two distinct lifted nonbasic
lines meet in at most two cells, since the two lines meet in at most
one point of $Q$, and each point has at most two ordered preimages.
Thus the bounds define a matroid.

Every pair of cells is independent and all rows and columns have rank
two. Each two-by-two rectangle is independent. It meets every row
and column in at most two cells, a cross in at most three, and a
matching in at most two. This proves total rank four and the product
condition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{E:ranktwo} for simple $M$]
The empty set and whole set present no difficulty. The inverse image
of a point is either a singleton or two cells forming a matching.
Each is closed, since the only dependent triples lie entirely within
one row or column. The inverse image of a basic line is $R_i\cup C_i$.
Each such cross has rank three and is closed. Indeed the cells
$(i,i),(i,j),(k,i)$ for $j,k\ne i$ are independent. Adjoining any
outside cell to this triple preserves independence, since no row or
column contains three, no matching contains the triple, and no
different cross contains it. For a nonbasic line the inverse image
is a matching of size at least two. At size two the preceding
point argument applies. Otherwise any three cells in it are independent
and belong to no other capacity-three block. Adjoining any outside
cell gives rank four. These are all possible proper flats of $Q$.
Thus the quotient requirement holds.

For greatestness, the row and column bounds are forced in every
tensor square. The cross bounds follow by subtracting the one common
cell in submodularity. Each lifted nonbasic line has to be a proper
flat in any ordered lift and hence has rank at most three. All
bounds are therefore necessary, proving the claim.
\end{proof}

\subsubsection{Loops, parallel classes and direct sums}

\begin{proof}[Completion of Theorem~\ref{E:ranktwo}]
In rank zero or one the prescribed structures are forced by loops
and parallelism. In rank two choose a representative of each nonloop
parallel class. In any square, replacing a letter by a parallel letter
preserves the parallel class of the resulting monomial, by the
row condition. The same holds in an ordered product by its fibres.
A monomial is a loop precisely when it contains one. Thus restriction
to representatives followed by reinstatement of these parallel copies
and loops is inverse to simplification at the level of these label
systems. Flat pullbacks remain flat, since flats contain all loops
and are unions of whole parallel classes. The weak comparison also
lifts. This reduces to the simple case.
\end{proof}

The quotient condition has a further advantage for disconnected
inputs. It forces the mixed rectangles in an ordered lift completely,
even when the product of two factors is not unique.

\begin{proposition}\label{E:directlift}
Let $M=\bigoplus_{i=1}^s M_i$ and let $Q$ be a prescribed symmetric
square. Write $Q_i$ for its pure restrictions and $Q_{ij}$, $i<j$,
for its mixed restrictions. Then $Q$ has an ordered lift precisely
when each $Q_i$ has one. The poset of lifts of $Q$ is the product
of the lift posets of $Q_i$.
\end{proposition}
\begin{proof}
A union of factor bases is a basis. Its degree-two monomials show
that the pure and mixed restrictions have ranks $\binom{r_i+1}2$
and $r_ir_j$, respectively. They are spanned by their respective
basis words. Their ranks add to the total, so these restrictions
form a direct sum. Each mixed restriction is a tensor product
by the fibres and rank. The ordered blocks $E_i\times E_j$ of a
tensor square likewise form a direct sum by the box rule and total
rank, where $E_i=E(M_i)$.

The quotient condition restricts to every block. Indeed if $P'$ is a
quotient of $P$, each flat of $P'|S$ is the intersection with $S$
of a flat of $P'$, hence of a flat of $P$. On an ordered mixed block
this gives a quotient of equal rank. Such a quotient is equality.
For if a rank increase on adjoining one element occurs in the quotient,
it occurs in the original matroid by inclusion of flats. Along a chain
adding all elements one at a time the total increases are equal, so
every increment agrees. Each ordering of the mixed block is therefore
forced to carry the corresponding copy of $Q_{ij}$.

Conversely choose any lift in each pure block. Take their direct sum
with the two ordered copies of every $Q_{ij}$. On each rectangle
of the original grid its ranks add to the product of the two factor
rank sums. The inverse image of a flat of $Q$ meets each mixed
ordering in a flat, and each pure block in a flat by the lift property.
Thus it is closed in the direct sum. The constructions are inverse
and comparisons are componentwise.
\end{proof}

This gives a greatest prescribed lift for every direct sum of matroids
of rank at most two. In particular the rank-three negative example
requires a connected component of rank at least three. The difference
between direct sums and truncated sums is essential. Across an
ordinary direct sum the mixed ranks are forced to multiply. Across
a rank-three truncation, the mixed ranks of two planes are forced to
be six, and Section~\ref{E:universal} supplies the missing structure.

\subsection{The boundary in higher degree}

For each integer $d\ge2$ consider the two assertions
\[
 \begin{split}
 S_d(M)&:\ \text{there is an ordinary symmetric power through degree }d,\\
 T_d(M)&:\ \text{there is a full ordered tensor power of degree }d .
 \end{split}
\]
Each assertion implies its lower-degree analogues, by multiplication
by fixed labels or fixing ordered coordinates. Field representations
give both assertions in every degree. The present results give the
following distinction.
\[
\begin{array}{l|cccc}
 &S_2&T_2&S_d\ (d\ge3)&T_d\ (d\ge3)\\\hline
 \text{non-Pappus \cite[Theorem~C]{Sprev}}&\text{no}&\text{yes}&\text{no}&\text{yes}\\
 \EX,\ H_1,\ H_3&\text{yes}&\text{no}&\text{no}&\text{no}\\
 \text{field-representable inputs}&\text{yes}&\text{yes}&\text{yes}&\text{yes}
\end{array}
\]

One can impose finite restrictions on a possible higher-degree
example without assuming a chosen relation between its powers.

\begin{proposition}\label{E:higher}
Suppose $M$ has an ordinary symmetric power through degree $d$.
\begin{enumerate}
\item If $M$ has $d$ restrictions on pairwise disjoint label sets
whose ranks add to the rank of their union, then those restrictions
have a $d$-factor tensor product. In particular, $d$ skew copies of a
matroid $K$ force $T_d(K)$.
\item If $d\ge3$ and $M$ has a Fano restriction, then the Fano plane
admits a tensor product with every minor of $M$.
\end{enumerate}
\end{proposition}
\begin{proof}
In the first assertion choose a basis on each restriction. Their
union extends to a basis of $M$. Products of one basis letter from
each side are distinct independent monomials. They span the mixed
block by substitution and its fibres are the required copies.
The second assertion follows from Theorem~\ref{E:cube} and the
minor calculation in Section~\ref{E:minor}.
\end{proof}

\subsection{The exact cost of separating slots by multiplicities}
\label{E:multiplicities}

A common attempt to reconstruct ordered slots is to give each slot
a different multiplicity before multiplying the words. Distinct
multiplicities alone do not suffice. We give a sharp bound for this
particular procedure that includes slots carrying higher powers.

Let $M$ be loopless of rank at least two, with an ordinary chain
through degree $D$. Fix positive integers $h_i,m_i$ for $1\le i\le s$,
with $\sum_i m_i h_i\le D$. An element of slot $i$ is a monomial
$u_i$ of degree $h_i$ on $E(M)$. Assume the degree-$m_i$ labels
$x^{m_i}$ induce a copy of $M$ under $x\mapsto x^{m_i}$ for each $i$.
This condition is needed to identify the slot matroids. It need not
hold merely because the chain exists.

\begin{theorem}[Bounded sums]\label{E:weights}
For each $i$ the degree-$k m_i$ labels $u^{m_i}$, with $u$ of degree
$k$, induce an ordinary power through degree $h_i$ of $M$ in the
compressed grading. Denote its top matroid by $P_i$. Fix any monomial
$w$ of degree $D-\sum_i m_i h_i$. The pullback from $Q_D$ under
\[
           (u_1,\ldots,u_s)\longmapsto w\prod_i u_i^{m_i}
\]
is an ordered tensor product of the $P_i$ if and only if all the
integers
\begin{equation}\label{E:sums}
                \sum_i m_i b_i,\qquad 0\le b_i\le h_i ,
\end{equation}
are distinct as the integer vector $(b_1,\ldots,b_s)$ varies.
Necessarily
\[
                 \sum_i m_i h_i\ge\prod_i(h_i+1)-1 .
\]
In the case of distinct sums, equality holds precisely for the
multiplicities which after reordering the slots satisfy
$m_1=1$ and $m_i=\prod_{j<i}(h_j+1)$.
\end{theorem}
\begin{proof}
For a slot, multiplication by a fixed compressed word is multiplication
by its $m_i$th power in the original chain. This gives all the slice
rules, with the correct first degree by hypothesis. On a basis $B$
of $M$ the compressed basis words are independent because they are
distinct monomials on $B$ in the original degree. They span by
substitution in the compressed alphabet. This proves the first claim.

For sufficiency, the exponent of any given letter after cancelling
$w$ determines all its exponents in the slots by \eqref{E:sums}.
Thus all tuples have distinct images. Fixing all but one entry
gives that slot's indicated power. Using the same basis $B$ throughout,
the products of the compressed basis words are independent in
degree $\sum_i m_i h_i$ by their distinctness. Multiplication by $w$
preserves independence. Substitution in the fibres gives the product
rank, hence all box ranks.

For necessity fix two independent letters $a,b$. In each slot the
$h_i+1$ words $a^j b^{h_i-j}$ are independent in $P_i$ by the
compressed basis property. The product of these sets must be
independent in an ordered tensor product. Equal sums in
\eqref{E:sums} for two choices force identical images in that box.
This proves necessity. Counting the available integers between zero
and $\sum_i m_i h_i$ gives the numerical bound.

For equality all integers in that interval must occur. Sort the
multiplicities increasingly. The first must be one. If the first
$i-1$ slots fill the interval from zero through $H$, the next
multiplicity must exceed $H$ for distinctness, and be at most $H+1$
to avoid a gap. Thus it is $H+1$. The new interval has
$(H+1)(h_i+1)$ elements. This proves the assertion inductively,
including the converse by the same interval partition.
\end{proof}

For $s$ single-letter slots the least degree allowed by the distinct
sums condition is $2^s-1$, attained only by the powers of two.
The diagonal hypotheses must still be verified for those powers
in the given chain. For example the
distinct weights $1,2,3$ fail already on two letters, since the
third weight is the sum of the first two. The conclusion concerns
the minimum degree of the specified multiplication map. It places
no lower bound on other constructions of an abstract tensor power.

\begin{corollary}\label{E:binary}
Suppose a loopless $M$ has the property that every ordinary square
induces $M$ on its diagonal labels. If $M$ has an ordinary power in
degree $2^s-1$, then it has an ordered tensor power of degree $s$.
\end{corollary}
\begin{proof}
Ranks zero and one follow directly, since the empty matroid and
the loopless rank-one matroids have tensor powers in every degree.
For rank at least two, we prove by induction that the degree-$2^i$
pure labels carry $M$ for $0\le i<s$.
Indeed once this holds for $i$, the compressed degree-two part with
multiplicity $2^i$ is a square of $M$ by the first assertion of
Theorem~\ref{E:weights}, whenever degree $2^{i+1}$ is available.
Apply the hypothesis to that square. Now use the equality case of
Theorem~\ref{E:weights} with all $h_i=1$.
\end{proof}

Theorem~\ref{E:fano} is one source of such a diagonal, and a useful
first test is that every basis generate the entire matroid by
closing under triples in Fano restrictions. Indeed the
diagonal basis labels then span all squares and are independent.
For a nonbasis $r$-set this alone would not ensure dependence. To
identify the entire diagonal matroid it suffices to require that
\emph{for every independent set}, closure under such triples generates
its full matroid closure. Then any basis of any subset spans all
its diagonal labels, proving equality of all ranks. This stronger
local condition applies, for example, to binary projective geometries
of rank at least three. The argument is one instance of a general
distinction between the numerical cost of separating slots and the
incidences needed to make the individual slots carry prescribed
matroids.

\subsection{The remaining implication}
\begin{question}\label{E:question}
For each fixed $d\ge3$, does $S_d(M)$ imply $T_d(M)$? Even the
following weaker question is distinct. Does $S_3(M)$ force $T_2(M)$?
\end{question}

Our construction disproves the same-degree implication for $d=2$
only. For $d\ge3$, a pair of characteristic obstructions consisting
of a Fano restriction and a non-Fano minor is already detected by
the cube. Increasing the number of disjoint summands does not evade
this obstruction. A different mechanism would be required to obtain
a higher-degree separation in this direction.

\clearpage\appendix
\section{Orbit representatives for the fourteen-point square}\label{E:data}
The encoding, orbit rule and verification in
Section~\ref{E:cert} make the following
list sufficient to reconstruct the matroid. Successive two-letter words
on the same line belong to a single block. The column of orbit sizes
can be omitted in a reconstruction.

\begingroup
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}rr>{\ttfamily\raggedright\arraybackslash}p{0.81\textwidth}@{}}
\toprule
$c$ & Orbit & \normalfont Representative\\
\midrule\endhead
\bottomrule\endfoot
2 & 21 & aa ab ac \\
2 & 28 & ab ad af \\
2 & 42 & ah ai aj \\
2 & 7 & aa bb cc \\
2 & 7 & af be cd \\
2 & 28 & ah bh ch \\
2 & 21 & aj bj cj \\
2 & 12 & hh hi hj \\
2 & 12 & hi hk hm \\
2 & 6 & hj ij jj \\
2 & 3 & hn ik jl \\
2 & 12 & hl il jl \\
3 & 7 & aa ab ac ad ae af ag ah ai aj ak al am an \\
3 & 4 & ah bh ch dh eh fh gh hh hi hj hk hl hm hn \\
3 & 3 & aj bj cj dj ej fj gj hj ij jj jk jl jm jn \\
3 & 1 & aa bb cc dd ee ff gg \\
3 & 7 & aa ab ac bb bc cc \\
3 & 28 & ab ad af bd be cd \\
3 & 6 & hh hi hj ii ij jj \\
3 & 4 & hi hk hm ik il jk \\
3 & 12 & hi hl hn ik il jl \\
3 & 84 & ab ad af bb bc \\
3 & 42 & aa ad ae bb cc \\
3 & 42 & aa af ag be cd \\
3 & 24 & hi hk hm ii ij \\
3 & 12 & hj hk hn ij jj \\
3 & 12 & hh hm hn ik jl \\
3 & 24 & hh hk hl il jl \\
3 & 12 & hj hl il jk jl \\
3 & 252 & ah ai aj bh ch \\
3 & 126 & ah ai aj bj cj \\
3 & 6 & hh ii jl jm \\
4 & 21 & aa ab ac ad ae af ag ah ai aj ak al am an bb bc cc \\
4 & 21 & aa ab ac ad ae af ag ah ai aj ak al am an bd be cd ce \\
4 & 84 & aa ab ac ad ae af ag ah ai aj ak al am an bh ch \\
4 & 63 & aa ab ac ad ae af ag ah ai aj ak al am an bj cj \\
4 & 84 & ah ai aj bh ch dh eh fh gh hh hi hj hk hl hm hn \\
4 & 12 & ah bh ch dh eh fh gh hh hi hj hk hl hm hn ii ij jj \\
4 & 12 & ah bh ch dh eh fh gh hh hi hj hk hl hm hn ik il jk jl \\
4 & 42 & ah ai aj bj cj dj ej fj gj hj ij jj jk jl jm jn \\
4 & 6 & aj bj cj dj ej fj gj hh hi hj ii ij jj jk jl jm jn \\
4 & 3 & aj bj cj dj ej fj gj hj hk hn ij ik in jj jk jl jm jn \\
4 & 12 & aj bj cj dj ej fj gj hj hl ij il jj jk jl jm jn \\
4 & 7 & aa ab ac bb bc cc dd ee ff gg \\
4 & 28 & aa af ag bb bd bf cc ce cf \\
4 & 84 & ac ad ag bb bd bf cd ce \\
4 & 21 & aa ad ae bg cf dd de ee \\
4 & 24 & hj hk hn ii ik im jk jl \\
4 & 12 & hh hm hn ii ik im jl jm \\
4 & 12 & hi hk hm ik il jj jk jn \\
4 & 6 & hh hk hl in jm kk kl ll \\
4 & 42 & ac ad ag bc be bf cc \\
4 & 84 & aa bb cc cd cg de df \\
4 & 12 & hh hk hl ii ik im jk \\
4 & 24 & hj hl ii il in jk jl \\
4 & 24 & hh hi hj im in jk jl \\
4 & 24 & hh hk hl ik jj jk jn \\
4 & 1 & hh ii jl jm kk lm nn \\
4 & 42 & ah ai aj bh bi bj ch ci cj \\
4 & 504 & ah ak al bh bi bj ch \\
4 & 126 & aj ak an bh bi bj cj \\
4 & 252 & ah ai aj bi ci dh eh \\
4 & 504 & ah ai aj bj cj dh eh \\
4 & 12 & hh ij jl jn kk lm \\
4 & 3 & hn ik jj jl ll mm \\
4 & 6 & hn ii jj kk ll \\
5 & 7 & aa ab ac ad ae af ag ah ai aj ak al am an bb bc bd be bf bg bh bi bj bk bl bm bn cc cd ce cf cg ch ci cj ck cl cm cn \\
5 & 6 & ah ai aj bh bi bj ch ci cj dh di dj eh ei ej fh fi fj gh gi gj hh hi hj hk hl hm hn ii ij ik il im in jj jk jl jm jn \\
5 & 28 & aa ab ac ad ae af ag ah ai aj ak al am an bh ch dh eh fh gh hh hi hj hk hl hm hn \\
5 & 21 & aa ab ac ad ae af ag ah ai aj ak al am an bj cj dj ej fj gj hj ij jj jk jl jm jn \\
5 & 3 & aj al bj bl cj cl dj dl ej el fj fl gj gl hj hl ij il jj jk jl jm jn kl ll lm ln \\
5 & 21 & aa ab ac ad ae af ag ah ai aj ak al am an bf bg cf cg dd de ee \\
5 & 84 & aa ab ac ad ae af ag ah ai aj ak al am an bh ch df dg ef eg \\
5 & 63 & aa ab ac ad ae af ag ah ai aj ak al am an bj cj df dg ef eg \\
5 & 84 & ah am an bh ch dh eh fh gh hh hi hj hk hl hm hn ik il jk jl \\
5 & 12 & ah bh ch dh eh fh gh hh hi hj hk hl hm hn im in jm jn kk kl ll \\
5 & 3 & aj bj cj dj ej fj gj hj hk hn ij ik in jj jk jl jm jn ll mm \\
5 & 7 & aa ad ae bb bd bf cc cd cg dd de df dg dh di dj dk dl dm dn ee ff gg \\
5 & 168 & aa ab ac ad ae af ag ah ai aj ak al am an bh ch dd de ee \\
5 & 126 & aa ab ac ad ae af ag ah ai aj ak al am an bj cj dd de ee \\
5 & 168 & ah ak al bh ch dh eh fh gh hh hi hj hk hl hm hn ii ij jj \\
5 & 42 & aj ak an bj cj dj ej fj gj hh hi hj ii ij jj jk jl jm jn \\
5 & 12 & ah bh ch dh eh fh gh hh hi hj hk hl hm hn ii ij jj kk kl ll \\
5 & 3 & aj bj cj dj ej fj gj hh hi hj ii ij jj jk jl jm jn kk kn lm nn \\
5 & 12 & aj bj cj dj ej fj gj hh hi hj ii ij jj jk jl jm jn kl ln \\
5 & 252 & aa ab ac ad ae af ag ah ai aj ak al am an bi ci dh eh \\
5 & 504 & aa ab ac ad ae af ag ah ai aj ak al am an bj cj dh eh \\
5 & 126 & aa ab ac ad ae af ag ah ai aj ak al am an bl cl dj ej \\
5 & 504 & ah ak al bh bi bj ch dh eh fh gh hh hi hj hk hl hm hn \\
5 & 126 & aj ak an bh bi bj cj dj ej fj gj hj ij jj jk jl jm jn \\
5 & 84 & aj ak an bj cj dj ej fj gj hj hl ij il jj jk jl jm jn \\
5 & 6 & aj bj cj dj ej fj gj hj hm ij im jj jk jl jm jn kl ln \\
5 & 28 & aa af ag bb be bg cc cd cg de df ef \\
5 & 12 & hj hk hn ii il in jm jn kk kl lm \\
5 & 12 & hi hl hn im in jj jk jn kl ll \\
5 & 12 & hh hm hn ii il in jn kl km lm \\
5 & 6 & hh hk hl in jj jm kk kl ll mm \\
5 & 24 & hi hl hn ii ij jk jm kl ll \\
5 & 4 & hj hl ij im jj kl km ll mm \\
5 & 2016 & ah ai aj bi bk bm ci dh eh \\
5 & 1008 & ah ai aj bj bk bn cj dh eh \\
5 & 2016 & ah ak al bl cl dh di dj eh \\
5 & 6 & hj hl ii jm jn kk lm ln \\
5 & 6 & hn ii jj jm kk ll lm \\
\end{longtable}
\endgroup

\section{Recovering the two thirteen-point certificates}\label{E:generators}

This appendix gives a procedure to reconstruct the two block
lists in Proposition~\ref{E:thirteen}. The intermediate sets
do not have to be flats. The proof uses only the final bounds
and the direct verification in that proposition.

For $k=2,3,4,5$ generate a list of sets of words. On the two pure
planes take the binary columns of Section~\ref{E:main} over the
fields of orders $2$ and $1009$, respectively. For a word $ij$ its
column consists of the six coefficients of the product of the
corresponding linear forms. For each independent $k$-subset of
these columns take the set of all labels whose columns lie in its
span, retaining only sets of size greater than $k$. This is done
separately on the two pure planes. In addition seed level two with
the copies of the thirteen dependent triples in every row, level
three with all rows, and level five with the unions of the rows
indexed by the points of each line, including two-point lines.

At each level $k$ store a family $\mathcal F_k$ of subsets of
$\Sym^2 E$ of size greater than $k$. The conventions below use only
completed lower levels. Set $C_1(\{w\})=\{w\}$, declare every
singleton eligible, and for a $k$-set $T$ remove its least word $w$
in lexicographic order. Declare $T$ eligible if $T-w$ is eligible
and $w\notin C_{k-1}(T-w)$. For a completed level $k$, define
$C_k(T)$ on eligible $k$-sets to be the unique member of
$\mathcal F_k$ containing $T$ if present, and $T$ otherwise.
At the start of level $k\ge3$, add to its seeds all sets $F\cup\{w\}$
with $F\in\mathcal F_{k-1}$ and $w$ outside $F$. Now perform these
operations until no change is possible.
\begin{enumerate}
\item Enlarge a current set containing an eligible $(k-1)$-set $T$
by adjoining $C_{k-1}(T)$.
\item Merge two current sets if they contain a common eligible
$k$-set.
\end{enumerate}
At level two the first operation is vacuous. The final family defines
$\mathcal F_k$. One implementation processes the seeds by decreasing
size, breaking ties by increasing integer code. It first merges a
new set with an existing set whenever possible, then enlarges it by
a lower closure, repeating the two tests. The operations terminate
because they enlarge labelled sets or decrease the number of sets.
More formally, start a labelled copy of every seed, even duplicates.
A merge replaces both copies by their union and requires all later
changes to be shared. The least stable enlargement is independent
of order, since inclusion of an eligible subset and all required
consequences are monotone. This also gives uniqueness for $C_k$.

At each level keep a set $F\in\mathcal F_k$ if no deletion of one
point from it belongs to $\mathcal F_{k-1}$, taking the latter to be
empty for $k=2$. From the resulting lists discard, at levels four
and five, any set which is a disjoint union of a retained set of
level two and a retained set of level $k-2$. Before this last step
the counts are
\[
\begin{array}{c|rrrr}
 k&2&3&4&5\\ \hline
 H_1&186&734&9360&34861\\
 H_3&186&725&9375&36746
\end{array}
\]
Assign capacity $k$ to each final set. Take the least-code members
of their orbits to recover the lists used above. The direct verifier
reads only the two lists. In particular no uniqueness or maximality
property of an erection procedure enters the proof.

\section*{Provenance and use of AI}
OpenAI Codex (GPT-6.3) contributed to the discovery of the constructions,
drafted the text and proofs, searched the literature and wrote
the verification programs. There has been no independent human
peer review. Run \texttt{python3 anc/run.py} in the extracted source
directory to reproduce the finite checks. Their scope is limited
to the examples and certificates tested.

\end{document}